\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=26mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{needspace}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp Isoperimetry for High-Dimensional Immersions},pdfauthor={Zimo Liu, Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Differential geometry}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\title[Sharp isoperimetry for immersions]{Sharp Isoperimetry for High-Dimensional Immersions}
\author[Z. Liu]{Zimo Liu\textsuperscript{1}}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother

\begin{document}
\begin{abstract}
We prove that there exists an absolute integer $n_0$ such that, for every $n\ge n_0$ and every $m\ge1$, each nonempty compact smooth $n$-dimensional immersion in $\mathbb R^{n+m}$ with smooth, possibly empty boundary satisfies
\[
 |\partial\Sigma|+\int_\Sigma|\mathbf H|\,dV\ge n\omega_n^{1/n}|\Sigma|^{1-1/n},
\]
where $\mathbf H$ is the trace of the second fundamental form and $\omega_n$ is the volume of the Euclidean unit ball. Equality holds precisely for embeddings onto closed balls in affine $n$-planes.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

The classical isoperimetric conjecture for minimal submanifolds asks whether a domain in a Euclidean minimal submanifold has at least as much boundary area as a Euclidean ball of the same volume, with equality only for flat balls. See Mondino and Spadaro \cite[Remark 3.4]{MS} for this formulation. For an arbitrary immersion one can ask the same question after adding the integral of the norm of the mean curvature vector to the boundary area.

Michael and Simon \cite{MiSi} established Sobolev inequalities for generalized submanifolds in arbitrary codimension. For area-minimizing integral currents, Almgren \cite{Alm} proved the Euclidean isoperimetric inequality with the sharp constant. For a smooth immersion, the boundary area and the integral of the mean curvature norm count all sheets, including those that overlap.

Brendle \cite{Br} proved the sharp inequality in codimensions one and two. The inequality through codimension four follows from Han and Xu \cite[Corollary 1.3]{HX} by taking the Euclidean unit ball and a constant function. For minimal surfaces Li, Wu, and Zhou \cite[Theorem 1.1]{LWZ} obtained the sharp inequality and the equality case in arbitrary codimension. We consider large intrinsic dimension and allow the codimension to vary without restriction.

Let $X:\Sigma^n\to\mathbb R^{n+m}$ be a smooth immersion of a nonempty compact smooth manifold with smooth, possibly empty boundary. Write $V$ for its volume and $B$ for its boundary area in the induced metric. We take $\Delta_\Sigma=\operatorname{div}_\Sigma\nabla_\Sigma$ and $\mathbf H=\Delta_\Sigma X$, the trace of the second fundamental form. All integrals are taken on the parameter manifold and thus count multiplicity. Let $\omega_n$ denote the volume of the unit ball in $\mathbb R^n$.

\begin{theorem}\label{thm:main}
There exists an absolute integer $n_0\ge3$ such that for every $n\ge n_0$, every $m\ge1$ and every immersion as above,
\begin{equation}\label{e1}
B+\int_\Sigma|\mathbf H|\,dV\ \ge\ n\omega_n^{1/n}V^{1-1/n} .
\end{equation}
Equality holds if and only if $\Sigma$ is connected and $X$ embeds it onto a closed Euclidean ball in an affine $n$-plane.\end{theorem}

For minimal immersions $\mathbf H=0$, so the theorem gives the Euclidean lower bound on boundary area alone. The result also applies to nonorientable manifolds.

The main difficulty is the variation of the tangent plane. On one fixed plane the logarithmic density of a Gaussian smoothing of a ball gives a divergence comparison with the sharp constant. Choosing the plane anew at each point would introduce derivatives of the tangent projection. We first construct a field independent of this projection and show that any component threatening the sharp bound must be close to a fixed plane. We then keep that plane fixed in the comparison equation and use the actual tangent plane only when taking the divergence. A square remaining in the normal estimate controls the resulting error. In the first comparison an absolute error tending to zero suffices. In the second we must control the error relative to the tilt.

Write $L_0=B+\int|\mathbf H|$. Testing the first variation against the position field gives $nV\le L_0\sup|X|$. Since $V>0$ and $0<\sup|X|<\infty$, we have $L_0>0$. A dilation by $\ell$ multiplies $L_0/V$ by $\ell^{-1}$. Choosing $\ell=L_0/V$ gives $L_0/V=1$. Put
\begin{equation*}
 \begin{gathered} V_B=\omega_n n^n,\qquad R=\frac{L_0}{n\omega_n^{1/n}V^{1-1/n}},\qquad n\log R=\log(V/V_B),\\
 \rho=dV/V,\qquad \Lambda=(d\sigma+|\mathbf H|dV)/V .
\end{gathered}
\end{equation*}

On the boundary, $\nu$ denotes the image of the outward unit conormal. In the interior it denotes $-\mathbf H/|\mathbf H|$ wherever the curvature is nonzero. Let $P$ be the orthogonal projection onto the immersed tangent space. For $u\in H^1(\Sigma)$ with $u\ge0,\ \rho u^2=1$, set
\begin{equation*}
\begin{gathered}
 f=u^2,\quad \mu=f\rho,\quad \xi=f\Lambda,\quad b_\xi=\xi(1),
 \quad H=\rho(f\log f),\quad E=\rho|\nabla u|^2,\\
 Z_f=2dX(\nabla u)/u,\quad
 m_f(p)=\sum_{X(q)=X(p)} f(q),\quad M_f=\mu\log(m_f/f).
 \end{gathered}
\end{equation*}

Set $Z_f=0$ where the density vanishes and use the trace on the boundary. A finite cover by embedded charts and the area formula make the multiplicity sum well defined almost everywhere for any representative of $f$. We write $\mu g=\int g\,d\mu$ and evaluate ambient fields at $X$. For any smooth ambient field $\mathcal F$, the first variation with weight $f$ gives
\begin{equation*}
\xi(\nu\cdot\mathcal F)=\mu(P:D\mathcal F+Z_f\cdot\mathcal F).
\end{equation*}

Indeed, $u^2\in W^{1,1}$, so smooth approximation and the trace theorem justify this identity. We use the Frobenius norm and denote the associated inner product by a colon. Constants implicit in $\lesssim$ are absolute unless a subscript indicates a dependence.

Let $P_0$ project onto the top $n$ eigendirections of $\mu P$. Write
\begin{equation*}
\theta=\operatorname{tr}((I-P_0)P),\qquad U=\mu\theta .
\end{equation*}

We calibrate the drift against a field $A_\mu=A_{X_\#\mu}$ obtained by inverting the Gaussian response of a ball at variances between $2n$ and $4n$ and averaging as in \eqref{e10}. For the uniform measure on an affine ball of radius $n$ centered at $c$, the field equals $x-c$ on the ball.

\begin{proposition}[Weighted estimate]\label{prop:weighted}
There exists an absolute $c_0>0$ such that for every $c\ge c_0$ and $K>0$ there are $\kappa=\kappa(c,K)>0$ and $n_1=n_1(c,K)\ge3$ with the following property. Let $n\ge n_1$, $m\ge1$, and let $X:\Sigma^n\to\mathbb R^{n+m}$ be any immersion as in Theorem~\ref{thm:main}, normalized by $L_0/V=1$. For any $u\in H^1(\Sigma)$ with $u\ge0$ and $\rho u^2=1$, suppose that $\mu=u^2\rho$ satisfies
\[\operatorname{Ent}_\mu g^2\le Kn\mu|\nabla g|^2\qquad(g\in C^1(\Sigma)).\]
Then, uniformly in $m,\Sigma,X$ and $u$,
\begin{equation}\label{e2}
J_c:=n\log R-\tfrac12H+n(b_\xi-1)-\mu(A_\mu\cdot Z_f)+cnE
 \ \ge\ \kappa\min(1,U+H+M_f+nE).
\end{equation}
\end{proposition}

\medskip\noindent\textbf{Organization of the paper.} Section~2 gives the Gaussian identities used in both comparisons. Section~3 decomposes normalized volume into measures satisfying the hypothesis of Proposition~\ref{prop:weighted} for a single $K$. Sections~4 and~5 recover a common plane from an almost optimal divergence bound. Sections~6 and~7 compare this plane with the tangent planes by a backward heat equation. Section~8 uses the normal part of the resulting error to control the tilt and prove Proposition~\ref{prop:weighted}. Section~9 averages the weighted inequality and proves rigidity.

\section{Gaussian smoothing}
We first relate Gaussian smoothing to pointwise estimation error and then estimate the Hessian of the smoothed ball potential. We use $\sigma$ for a standard deviation and $s,t$ for variances. The subscript in $i_{\sqrt t}$ is always a standard deviation.

For the pointwise identity let $\rho$ denote a compactly supported probability measure in the ambient space. Let $\gamma_\sigma$ be the centered Gaussian density with covariance $\sigma ^2I$ and put $p_\sigma =\gamma_\sigma *\rho$. Let $G$ denote a standard Gaussian vector.

Write $i_\sigma (x)$ for the relative entropy of $\gamma_\sigma (\cdot-x)$ with respect to $p_\sigma$, and put $I_\sigma =\int i_\sigma d\rho$. The posterior mean and the derivative of the local entropy satisfy
\begin{equation}\label{e3}
a_\sigma (y)=y+\sigma ^2\nabla\log p_\sigma (y),\qquad
 -\sigma \partial_\sigma i_\sigma (x)=\frac{\mathbb E|x-a_\sigma (x+\sigma G)|^2}{\sigma ^2}.
\end{equation}

The first identity follows by differentiating the convolution. For the second, put $u=\gamma_\sigma (\cdot-x),v=p_\sigma$. Both densities satisfy $\partial_\sigma u=\sigma \Delta u$. Differentiating $\int u\log(u/v)$ and integrating by parts gives
\begin{equation*}
\partial_\sigma i_\sigma (x)=-\sigma \int u\,|\nabla\log u-\nabla\log v|^2 .
\end{equation*}

The first identity now gives \eqref{e3}. Compact support implies polynomial growth of the logarithms and their derivatives on compact intervals of positive scales. Cutoffs on expanding balls therefore justify the integrations by parts. By convexity of $-\log$,
\begin{equation*}
0\le i_\sigma (x)\le\int |x-y|^2/(2\sigma ^2)\,d\rho(y).
\end{equation*}

Thus integrating the derivative to infinity introduces no integration constant.

This is a pointwise form of the relation between information and squared error in Gaussian channels \cite{GSV}. The subscript of $i$ always denotes standard deviation. For the posterior mean $m_t$ and the heat semigroup $H_t$ we use variance $t$, so $m_t=a_{\sqrt t}$.

To invert the response of a ball we need bounds on the radial and transverse derivatives after smoothing.

Let $H_t$ denote convolution with the centered Gaussian of variance $t$ and set $V_t=-\log H_t(\mathbf1_{B_r}/|B_r|)$. More generally, for the uniform prior on a bounded convex body, the posterior mean and the Hessian satisfy
\begin{equation}\label{e4}
u_t(z)=z-t\nabla V_t(z),\qquad
 D u_t=\operatorname{Cov}(X\mid X+\sqrt tG=z)/t,\qquad
 0<D^2V_t\le I/t .
\end{equation}

Differentiation gives the first two identities and the upper Hessian bound. For strict positivity project the conditional law onto any unit direction. The convex body has nonempty interior, so the projected support is a bounded interval of positive length. By Pr\'ekopa's theorem its density on the interior $(a,b)$ of its bounded support is proportional to
$\exp(-(x-z_1)^2/(2t)-W(x))$, where $z_1$ is the projected observation and $W$ is convex. Thus $W$ is locally Lipschitz and its right derivative $W'_+$ is nondecreasing.

For $I=[a',b']\subset(a,b)$ let $p_I$ be the normalized conditional density on $I$, with mean $m_I$. Integrating $(x-m_I)(-p_I'(x))$ by parts using absolute continuity gives
\[
 \begin{aligned}
 1={}&t^{-1}\operatorname{Var}_I(X_1)+\operatorname{Cov}_I(X_1,W'_+(X_1))\\
 &+(b'-m_I)p_I(b')+(m_I-a')p_I(a').
 \end{aligned}
\]
For independent copies $X_1,X'_1$ with density $p_I$, twice the covariance is the expectation of
$(X_1-X'_1)(W'_+(X_1)-W'_+(X'_1))\ge0$.
Let $I$ increase to $(a,b)$. Bounded support gives convergence of the first two moments, so the limiting variance is at most $t$. Equality would force the covariance and both boundary terms to vanish in the limit. Fatou's lemma on the product of the original marginal laws then forces $W'_+$ to be constant almost everywhere. Hence $W$ is affine, and the density has positive one-sided limits at both finite endpoints. Since the limiting mean lies strictly between them, the boundary terms have positive limits, a contradiction. Thus every directional variance is strictly less than $t$, proving \eqref{e4}.

For a ball the potential is convex as a function of squared radius. To prove this, let $v_s(d)$ be the value of the potential at variance $s$ and distance $d$ from the center. Temporarily denote the radius of the ball by $R$.

Put $x=R^2/(2s)$, $u=d^2/(2s)$ and $a=n/2>0$. We first take $u>0$ and recover $d=0$ by continuity. Up to a factor independent of $d$, the smoothed density is
\begin{equation*}
e^{-u}H(u),\qquad H(u)=\sum_{j=0}^\infty\frac{u^j}{j!}p_j,\qquad
 p_j=\frac{\int_0^x t^{a+j-1}e^{-t}dt}{\Gamma(a+j)} .
\end{equation*}

Indeed, expand the exponential in the translated Gaussian and integrate over the ball. Odd terms vanish. In each even term the radial power is $n-1+2j$, the ratio of the truncated integral to the full integral is $p_j$, and the Gaussian moment generating function gives the full coefficient. Integration by parts yields
\begin{equation*}
p_{j+1}/p_j=1-\frac{e^{-x}}{(a+j)\int_0^1 w^{a+j-1}e^{-xw}dw}.
\end{equation*}

The substitution $w=r^{1/(a+j)}$ shows that the denominator decreases with $j$. Thus $H'/H$ is an average of the decreasing sequence $p_{j+1}/p_j$ with weights $p_j u^j/j!$. It is nonincreasing in $u$ since its derivative times $u$ equals the covariance with $j$. Hence $v_s$ is convex in $d^2$ and its radial second derivative dominates its transverse second derivative.

In particular, for $B_r^n$, with $\tau=r^2/n$ and $e=z/|z|$ chosen arbitrarily at the origin, we obtain
\begin{equation}\label{e5}
K_t=D^2V_t=kI+d\,ee^\top ,\quad
 (1-\tau/t)_+/t\le k\le k+d\le1/t,\quad k>0.
\end{equation}

Indeed, the transverse eigenvalue is nondecreasing in the radius. At the origin the lower bound follows from \eqref{e4} and the trace bound $r^2$ on the conditional covariance.
\section{Probability decompositions and calibration}

The weighted estimate requires a logarithmic Sobolev inequality with a prescribed constant. We first construct a decomposition of volume into measures satisfying this requirement and then estimate the average cost of the decomposition.

Let $M$ be a smooth compact Riemannian manifold, possibly disconnected and possibly with smooth boundary. Let $\rho$ be a smooth positive probability density and write $\rho f=\int f\,d\rho$. For nonnegative $f$ define
\begin{equation*}
{\rm Ent}_\rho f=\rho(f\log f)-(\rho f)\log(\rho f),\qquad 0\log 0=0 .
\end{equation*}

Fix $a>0$. Equip the set $\mathcal U=\{u\ge0,\ \rho u^2=1\}$ in $L^2(\rho)$ with the strong topology. Define
\begin{equation}\label{e6}
\rho_u=u^2\rho,\quad H(u)={\rm Ent}_\rho u^2,\quad
 E(u)=\rho|\nabla u|^2,\quad
 S_a(\rho)=\sup_{\pi}\int [H(u)-a E(u)]\,d\pi(u).
\end{equation}

Here $\pi$ ranges over probability measures on $\mathcal U$ satisfying $\int\rho_u\,d\pi=\rho$ and $\int E\,d\pi<\infty$. Outside $H^1$ set $E=+\infty$. We may view $u$ as a random label drawn at a point $p$ with conditional law $u(p)^2d\pi(u)$. Its mutual information with the point is $I_\pi=\int H\,d\pi$. Write $D_\pi=\int E\,d\pi$. Then $4D_\pi$ is the average Fisher information of the conditional law relative to the label marginal.

\begin{lemma}[Probability decomposition]\label{lem:decomp}
The supremum is finite and attained. For each optimizer $\pi$, for $\pi$-almost every $u$ and simultaneously for all real-valued $C^1$ functions $g$,
\begin{equation}\label{e7}
{\rm Ent}_{\rho_u} g^2\le a\,\rho_u|\nabla g|^2.
\end{equation}

The density $u^2$ may vanish. Gradients are always taken on the original manifold. If $0<b<a$, then
\begin{equation}\label{e8}
0\le S_a=I_\pi-aD_\pi\le S_b,\qquad
 D_\pi\le\frac{S_b-S_a}{a-b},\qquad
 I_\pi\le\frac{a S_b-b S_a}{a-b}.
\end{equation}
\end{lemma}

\begin{proof}

\emph{Step 1 (Compactness).}
For some $q>2$, Jensen's inequality and Sobolev embedding on the compact manifold give
\begin{equation*}
H(u)\le \frac{2}{q-2}\log\rho u^q\le C_M+C_M\log(1+E(u)).
\end{equation*}

The constants here may depend on the metric and $\rho$ and enter only the existence proof. In the strong $L^2$ topology, $E$ is lower semicontinuous with compact sublevels by Rellich's theorem. On energy sublevels $u^2\log u^2$ is uniformly integrable, so $H$ is continuous. Extending $H-aE$ by $-\infty$ at infinite energy gives a bounded-above upper semicontinuous function. Testing with $u=1$ gives $S_a\ge0$. The logarithmic bound above forces bounded mean energy along a maximizing sequence, hence tightness. The barycenter constraint passes to weak limits since, for continuous $\varphi$, the function $\rho(u^2\varphi)$ is bounded and continuous. Upper semicontinuity gives attainment. Testing $S_b$ with the same decomposition gives \eqref{e8}.

\par\smallskip\emph{Step 2 (Refining a component).}

Fix a finite family of nonnegative $C^1$ functions $g_j$ satisfying $\sum_j g_j^2=1$. Split $\rho_u$ into components of masses $p_j=\rho_u g_j^2$ with labels $u g_j/\sqrt{p_j}$, omitting zero masses. The barycenter is unchanged. The gains in entropy and energy are respectively
\begin{equation*}
\sum_j {\rm Ent}_{\rho_u}g_j^2,\qquad \sum_j \rho_u|\nabla g_j|^2 .
\end{equation*}

The second identity uses $\sum g_j\nabla g_j=0$. Each product of zero mass vanishes in $H^1$. The net gain is measurable in $u$ and uniformly bounded for the fixed family. If positive on a set of positive measure, refinement on that set alone would improve \eqref{e6}.

Take $g_1=\sqrt t\,g,\ g_2=(1-tg^2)^{1/2}$ with $g\ge0$ and $t>0$ sufficiently small. The second label contributes $O_g(t^2)$ to both entropy and energy. Divide by $t$ and pass to zero along a countable sequence to get \eqref{e7}. For signed functions use a signed $g_1$ and take the absolute value of the product, preserving the squared weak gradient. A countable dense subset of $C^1$ and continuity make the exceptional set independent of $g$. Expansion at $1+t g$ also gives
\begin{equation}\label{e9}
2\,{\rm Var}_{\rho_u}g\le a\,\rho_u|\nabla g|^2.
\end{equation}
\end{proof}

The drift term in \eqref{e2} depends on the component through its position distribution. To compare these terms across components, we calibrate a single radial map against the uniform law on a ball.

Fix integers $n\ge2$ and $D\ge n$. Let $B$ denote the ball of radius $n$ centered at the origin in an $n$-dimensional plane, equipped with uniform probability. For a compactly supported probability $\gamma$ in $\mathbb R^D$, let $m_t^\gamma$ be the conditional mean of position given $Y=X+\sqrt t G$, with $G$ an independent standard Gaussian. Define
\begin{equation*}
v_t^\gamma(x)=\mathbb E_G[x-m_t^\gamma(x+\sqrt t G)]/\sqrt t,\qquad
 \phi_t(r)=e\cdot v_t^B(r e)\quad (r\ge0).
\end{equation*}

Here $e$ is any unit vector in the plane. We use this response only for $2n\le t\le4n$. By \eqref{e5} and the formula for the posterior mean,
\begin{equation*}
\phi_t(0)=0,\qquad (2\sqrt t)^{-1}\le\phi_t'(r)\le1/\sqrt t .
\end{equation*}

Indeed, on this plane $v_t^B$ is $\sqrt t$ times a second Gaussian average of the gradient of the negative log-density. Differentiating gives the bounds. Thus $\phi_t$ maps bijectively onto $[0,\infty)$. Invert radially and project onto the closed ball by setting
\begin{equation}\label{e10}
\mathcal{Q}_t(v)=\min\{n,\phi_t^{-1}(|v|)\}\,v/|v|,\quad \mathcal{Q}_t(0)=0,\qquad
  A_\gamma(x)=\int_{2n}^{4n} \mathcal{Q}_t(v_t^\gamma(x))\,\frac{4n\,dt}{t^2}.
\end{equation}

In every ambient dimension $\mathcal{Q}_t$ is $2\sqrt t$-Lipschitz. Indeed, the radial derivative of the inverse is bounded by $2\sqrt t$ and its transverse factor satisfies $\phi_t^{-1}(r)/r\le 2\sqrt t$ for $r>0$ by integration from zero. Metric projection preserves the bound. The integration weight has mass one. Thus $|A_\gamma|\le n$. For the uniform law $\gamma$ on an affine ball of radius $n$, we have $A_\gamma(x)=x-c$ throughout the closed ball, where $c$ is its center.  For priors supported on a common compact set, weak convergence gives locally uniform convergence of $A$. Indeed, on bounded observation sets the posterior numerators and denominators converge uniformly over the time interval and the denominators stay bounded away from zero. The support bound controls the remaining Gaussian tail.
For fixed $\gamma$, the spatial derivatives of $v_t^\gamma$ are locally bounded uniformly on $[2n,4n]$ by differentiation under the Gaussian integral. The Lipschitz bound for $\mathcal{Q}_t$ therefore makes $A_\gamma$ locally Lipschitz.

The following estimate controls the change of the field by the decrease in relative entropy over the same range of variances.

For compactly supported priors $\gamma,\zeta$ we have
\begin{equation}\label{e11}
\int |A_\gamma-A_\zeta|^2d\gamma
    \le32n\left[D(p^\gamma_{2n}\,\Vert\, p^\zeta_{2n})
                -D(p^\gamma_{4n}\,\Vert\, p^\zeta_{4n})\right]
    \le32n D(\gamma\,\Vert\,\zeta) .
\end{equation}

Here $p_t$ is the density after adding Gaussian noise of variance $t$ and $D(\cdot\,\Vert\,\cdot)$ denotes relative entropy. The integration by parts in \eqref{e3} for two heat solutions gives
\begin{equation*}
-2\frac{d}{dt}D(p^\gamma_t\,\Vert\, p^\zeta_t)
 =\int |m_t^\gamma-m_t^\zeta|^2\,p^\gamma_t\,dy/t^2 .
\end{equation*}

For both priors use the same observation $y=x+\sqrt t G$. The Lipschitz constant $2\sqrt t$ of $\mathcal{Q}_t$ cancels the factor $1/\sqrt t$ in the definition of $v_t^\gamma$. Applying Jensen's inequality first to the probability measure $4n\,dt/t^2$ and then to the noise gives
\[
 \begin{aligned}
 \int|A_\gamma-A_\zeta|^2\,d\gamma
 &\le \int_{2n}^{4n}4t\int|v_t^\gamma-v_t^\zeta|^2\,d\gamma\,\frac{4n\,dt}{t^2}\\
 &\le 16n\int_{2n}^{4n}\int|m_t^\gamma(y)-m_t^\zeta(y)|^2
                   p_t^\gamma(y)\,dy\,\frac{dt}{t^2}.
 \end{aligned}
\]
Integrating the entropy derivative evaluates the last expression as the difference in \eqref{e11} multiplied by $32n$. Data processing bounds the entropy at time $2n$ by the initial relative entropy.

Take $M,\rho,\rho_u$ as in \eqref{e6}, with a smooth isometric immersion $X:M\to\mathbb R^D$. Subscripts $\rho,\mu$ in \eqref{e10} refer to pushforwards under $X$. Put $f=u^2$, $\mu=f\rho$ and $Z_f=dX(\nabla f)/f$, extended by zero on the zero set of the density. Then $\mu|Z_f|^2\le4 E(u)$. For every decomposition admissible in \eqref{e6},
\begin{equation}\label{e12}
\left|\int \mu[A_\mu(X)\cdot Z_f]\,d\pi\right|
 \le 8\sqrt{2n D_\pi\,[I(J;Y_{2n})-I(J;Y_{4n})]}
 \le 8\sqrt{2n D_\pi I_\pi}.
\end{equation}

Since $\int\|u^2\|_{W^{1,1}}d\pi\le 1+2\sqrt{D_\pi}$, the barycenter identity holds in $W^{1,1}$. Taking weak derivatives and boundary traces gives zero average derivative and $\int b_\xi d\pi=1$. In particular,
\[
 \int\mu[A_\rho(X)\cdot Z_f]\,d\pi
 =\rho\left[A_\rho(X)\cdot dX\left(\int\nabla f\,d\pi\right)\right]=0 .
\]
After subtracting this common field, Cauchy--Schwarz bounds the square of the left side of \eqref{e12} by
\[
 4D_\pi\int\mu\big[|A_\mu(X)-A_\rho(X)|^2\big]\,d\pi.
\]
Conditionally on the label $J=u$, the noisy position $Y_t$ has the smoothed law of $X_\#\rho_u$. Its marginal is the smoothed law of $X_\#\rho$ by the barycenter identity. Thus the mean relative entropy of the conditional laws against the marginal is $I(J;Y_t)$. Applying \eqref{e11} gives the first bound of \eqref{e12}, and data processing from the parameter point to $Y_{2n}$ gives the second.

Apply Lemma~\ref{lem:decomp} to normalized volume.
Choose $K=\max(8c,8192)$ and $a=Kn$. The constant density is admissible, so $KnD_\pi\le I_\pi$. The two potentially positive contributions to the average of \eqref{e2} satisfy
\[
 8\sqrt{2nD_\pi I_\pi}\le 8\sqrt{2/K}\,I_\pi\le I_\pi/8,\qquad
 cnD_\pi\le (c/K)I_\pi\le I_\pi/8.
\]
The term $n(b_\xi-1)$ averages to zero. Combining these estimates with the entropy contribution $-I_\pi/2$ yields
\begin{equation}\label{e13}
\int J_c\,d\pi\le n\log R-I_\pi/4,\qquad
 \operatorname{Ent}_\mu g^2\le Kn\mu|\nabla g|^2
 \quad(\pi\text{-almost everywhere}).
\end{equation}

It remains to identify the limit of the smoothed densities on the immersion. At a point with several preimages this limit records the sum of the weights on all sheets.

Recall that $V_B=\omega_n n^n$. The prior in $i_{\sqrt s}$ is $\gamma=X_\#\mu$ and $s$ is the variance. Set
\begin{equation*}
e_s(x)=i_{\sqrt s}(x)+\tfrac n2\log(2\pi\mathrm e s)-\log V_B,\qquad
 e_0(p)=n\log R-\log m_f(p).
\end{equation*}

For each fixed immersion and density,
\begin{equation}\label{e14}
e_s(X)\longrightarrow e_0\quad\text{in }L^1(\mu),\qquad
 \xi(\mathcal F\cdot\nu)=\mu(P:D\mathcal F+\mathcal F\cdot Z_f).
\end{equation}

The second identity is the first variation for every smooth ambient field. Moreover, $X_\#\xi$ is supported on $\operatorname{supp}\gamma$. If $u=0$ almost everywhere on the preimage of an open set, its trace vanishes on the corresponding boundary patch.

First take $\gamma_0=X_\#\rho$. Write $p_s^0$ for its density at variance $s$ and put $D=n+m$. A finite cover by bi-Lipschitz charts and boundary half-ball charts bounds the mass of small balls centered on the support between $c r^n$ and $C r^n$, uniformly for the fixed immersion. Thus
\begin{equation*}
c' e^{-(1+|G|)^2/2}\le
 s^{m/2}p_s^0(x+\sqrt s G)\le C'.
\end{equation*}

For the lower bound integrate over $B_{\sqrt s}(x)$. For the upper bound sum over shells of thickness $\sqrt s$ about the observation. The bounds imply
\[
 \big|\log(s^{m/2}p_s^0(x+\sqrt sG))\big|\le C''(1+|G|^2),
\]
an integrable majorant under the product of $\mu$ and standard Gaussian measure. For $\rho$-almost every $p\in\Sigma$, the point $x=X(p)$ avoids $X(\partial\Sigma)$ and all sheets through $x$ have the same tangent plane. Indeed, where tangent planes differ the intersection of two charts lies locally in a smooth submanifold of smaller dimension. Rescaling each chart by the length scale $\sqrt s$ and using the same shell bound on the tails gives
\begin{equation*}
s^{m/2}p_s^0(x+\sqrt s G)\longrightarrow
 \frac{m_1}{V}(2\pi)^{-m/2}\exp(-|(I-P)G|^2/2).
\end{equation*}

Substitute the logarithm in the relative entropy. By $\mathbb E|(I-P)G|^2=m$ and dominated convergence we obtain the limit $n\log R-\log m_1$, also in $L^1(\mu)$.

Changing the prior subtracts the noise average of the log ratio of the smoothed densities. Put $\ell=d\gamma/d\gamma_0=m_f/m_1$. Under the reference law $(X,G)\sim\gamma_0\otimes\gamma_{\rm Gauss}$ the ratio is $\ell_s=\mathbb E_0[\ell(X)\mid X+\sqrt s G]$. Approximation by bounded continuous functions and conditional expectation contraction give $\ell_s\to\ell(X)$ in $L^1$. Under the law tilted by $\ell(X)$ we therefore have $\log\ell_s\to\log\ell(X)$ in probability. For the positive tail use $\ell_s\log^+\ell_s\le\mathbb E_0[\ell\log^+\ell\mid X+\sqrt sG]$. The right side is uniformly integrable since $\rho(f\log^+f)<\infty$. For the negative tail use $\sup_{0<r<e^{-L}}r|\log r|\to0$ under the reference law. This proves $L^1$ convergence of the logarithms under the tilted law. Averaging over noise yields \eqref{e14}.

\section{A comparison field independent of the tangent plane}

\begin{lemma}[Local comparison]\label{lem:local}
In this section $\sigma$ denotes standard deviation and $0<\epsilon\le 1$. For every compactly supported prior and all sufficiently large $n$, there is a locally Lipschitz field $Y$ with $|Y|\le n/2$ such that almost everywhere in the ambient space, simultaneously for every orthogonal projection $P$ of rank $n$,
\begin{equation}\label{e15}
i_\epsilon(x)+2P:DY\ge n\log(\sqrt n/\epsilon)+n-\tfrac12\log(\pi n)
 +\mathcal A(\epsilon)-C L^{-2},\quad L=n^{1/16}.
\end{equation}

Here $\mathcal A(u)=u^2/2+\int_0^u Q(\sigma)\,d\sigma /\sigma$ and we define $Q$ below. Section~5 uses the remainders in this comparison to recover the tangent projection.
\end{lemma}

The first estimate concerns one component of the noise. Its integral supplies the constant term in the divergence comparison.

Denote the standard normal density by $\phi$ and its upper tail by $\bar\Phi$. For $y\in\mathbb R$ define
\begin{equation*}
h(y)=\phi(y)/\bar\Phi(y),\qquad
 F(y,t)=\max_{0\le v\le1}\{vt+h(y)(1-v^2)/2\}.
\end{equation*}

The conditional mean $h(y)$ given $G>y$ satisfies $h(y)>\max(y,0)$. Differentiation and integration by parts give
\begin{equation*}
0<h'(y)=h(y)(h(y)-y)=1-\operatorname{Var}(G\mid G>y)<1 .
\end{equation*}

In particular $h(y)\le 1+y_+$. The maximizer is $v=\min(1,t_+/h)$, so $F$ is $C^1$ with $0\le F_t\le1,\ 0\le F_y\le1/2$. We claim that
\begin{equation}\label{e16}
2y F(y,t)-2 F_y(y,t)\le t^2+y h(y)-h'(y).
\end{equation}

For $0\le t\le h$ we have $F=(t^2+h^2)/(2h)$, and the formula for $h'$ gives equality. For $t<0$ the difference is $t^2$. For $t>h$ it is $(t-y)^2-(h-y)^2$, which is nonnegative.

Fix $\sigma >0$. We use bounded smooth gradients $a_\sigma$ of convex functions with bounded derivatives on compact intervals of positive scales. At a fixed point $x$ put
\begin{equation*}
w=\frac{x-a_\sigma (x+\sigma G)}\sigma,\qquad v=\mathbb E w,\qquad
 g=e\cdot G,\quad W(g)=\mathbb E[w\cdot e\mid g],\quad T(g)=W(g)+g
\end{equation*}
where $|e|=1$. Throughout the pointwise calculations the expectation is over the standard Gaussian $G$ alone. Define
\begin{equation*}
\Psi_e=\mathbb E F(\sigma +g,T(g)),\qquad
 Q(\sigma)=\sigma \,\mathbb E[h(\sigma +g)-\sigma ].
\end{equation*}

Write $\mathcal D=\sigma D_x$ and denote directional derivatives by $\mathcal D_l$, holding $e$ fixed. Then $\mathcal D_e T=T'(g)=1+W'(g)\le1$ by $Da_\sigma \ge0$. Applying \eqref{e16} and integrating by parts in $g$ gives
\begin{equation}\label{e17}
2(\sigma \Psi_e+\mathcal D_e\Psi_e)
 =2\mathbb E[(\sigma +g)F-F_y]\le\mathbb E T^2+\sigma \,\mathbb E h(\sigma +g).
\end{equation}

The first equality uses $\mathcal D_e\Psi_e=\mathbb E F_t T'$. For $l\perp e$, integration by parts in the orthogonal Gaussian variables gives
\begin{equation*}
\mathcal D_l\Psi_e=\mathbb E[F_t\,(l\cdot G)(w\cdot e-W(g))].
\end{equation*}

Combining these identities with the definitions yields
\begin{equation}\label{e18}
\begin{aligned}
 \Psi_e&\ge\max(e\cdot v,\tfrac12\mathbb E h(\sigma +g)),\\
 \Psi_e&\le |v|+\|w\cdot e-v\cdot e\|_2+3+\sigma,\\
 |\mathcal D\Psi_e|&\le C(1+\|w\cdot e\|_2).
 \end{aligned}
\end{equation}

For the parallel derivative subtract $gF(\sigma,0)$ inside $\mathbb E[gF-F_y]$ and use the two partial derivative bounds. For the transverse derivative apply Cauchy--Schwarz in each unit direction.

\begin{lemma}[Angular comparison and logarithmic integral]\label{lem:angular}
For the functions defined above, $0<Q(\sigma)<1$ for every $\sigma>0$.

For an orthogonal projection $P$ put $p=|Pe|^2,\ r=1-p,\ l=Pe-p e$, so $l\perp e,\ |l|^2=pr$. We have
\begin{equation}\label{e19}
\|w+P G\|_2^2+\sigma ^2-2\sigma \Psi_e-2\mathcal D_{Pe}\Psi_e
 \ge -Q(\sigma)-2r .
\end{equation}

For $B\ge2$,
\begin{equation}\label{e20}
\int_0^B Q(\sigma)\frac{d\sigma }\sigma
 =\log B+\tfrac12\log(2\pi)-\tfrac12+O(B^{-2}).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Step 1 (The angular estimate).}
In the $e$ component let $w_{\rm c}=w\cdot e-W(g)$, which has conditional mean zero. The squared norm is at least
$\mathbb E(W+p g)^2+\mathbb E(w_{\rm c}+l\cdot G)^2$. The second term plus $-2\mathcal D_l\Psi_e$ equals
\begin{equation*}
\mathbb E[w_{\rm c}+(1-F_t)l\cdot G]^2+\mathbb E[(2F_t-F_t^2)(l\cdot G)^2]\ge0.
\end{equation*}

The first term plus $-2p\mathcal D_e\Psi_e$ exceeds $\mathbb E T^2-2\mathcal D_e\Psi_e$ by
\begin{equation*}
r^2+2r\mathbb E[(F_t-1)T']\ge-2r,
\end{equation*}
since $\mathbb E gT=\mathbb E T'$ and $T'\le1,\ 0\le F_t\le1$. Substitution of \eqref{e17} proves the bound.

\par\smallskip\emph{Step 2 (The constant in the logarithmic integral).}

We have $0<Q(\sigma)<1$. Positivity follows from $h(y)>y$. Integration by parts gives $\mathbb E h^2=\sigma \mathbb E h+2\mathbb E h'$, whence
\begin{equation*}
1-Q(\sigma)=\mathbb E(h(\sigma +g)-\sigma -g)^2>0 .
\end{equation*}

To evaluate the integral in \eqref{e20}, use $h=-(\log\bar\Phi)'$, and $\bar\Phi(g)$ is uniform on $(0,1)$ with expected logarithm $-1$. The left side equals
$\mathbb E[-\log\bar\Phi(B+g)]-B^2/2-1$. For $y>0$, integration by parts gives
\begin{equation*}
\frac{y}{1+y^2}\phi(y)\le\bar\Phi(y)\le\phi(y)/y .
\end{equation*}

On $|g|\le B/2$ use these bounds and the expansion $\log(B+g)=\log B+g/B+O(g^2/B^2)$. On the complement, $-\log\bar\Phi(B+g)\le C(1+B^2+g^2)$ and the integral is exponentially small. This proves \eqref{e20}. On $|g|\le \sigma /2$ the same bounds give $1-Q(\sigma)=O(\sigma ^{-2})$ after averaging, using $h(y)\le1+y_+$ on the complement.
\end{proof}

We now combine the one-dimensional estimate with the first three Gaussian coefficients of the posterior error. The resulting field will have a single length parameter at each point, common to all scales.

For the prior in \eqref{e15} let $a_\sigma$ denote the posterior mean. At fixed $\sigma$ we have $D a_\sigma =\operatorname{Cov}(X\mid X+\sigma G=\cdot)/\sigma ^2$, so $a_\sigma$ is a bounded gradient of a convex function, with all spatial derivatives bounded on compact intervals of positive scales. Here $X$ has the prescribed prior. Retain $w,v,\mathcal D$ and take $G$ independent. Put
\begin{equation*}
B=-\mathbb E w\otimes G,\qquad
 C_2=\mathcal D B,\qquad C_3=\mathcal D C_2 .
\end{equation*}

Then
\begin{equation}\label{e21}
\begin{aligned}\mathcal D v&=I-B,\\
 (C_2)_{ijk}&=-\mathbb E w_i(G_jG_k-\delta_{jk}),\\
 (C_3)_{ijkl}&=-\mathbb E w_i(G_jG_kG_l-G_j\delta_{kl}-G_k\delta_{jl}-G_l\delta_{jk}).\end{aligned}
\end{equation}

These identities follow by differentiating the Gaussian convolution. The tensors $B,C_2,C_3$ of orders two, three, and four are fully symmetric. Output indices come first. We use Euclidean tensor norms, Hilbert--Schmidt matrix norms and the indicated operator norms. For random vectors we use $\|\cdot\|_2$.

Set
\begin{equation*}
L=n^{1/16},\qquad a=L^{-2},\qquad A=L,\qquad \delta=1/8,\qquad
 z=\sigma /\sqrt n,\quad k_0=(1+z^2)^{-1}.
\end{equation*}

For large $n$ the intervals $[a,2A]$ and $[\sqrt n/(2L),2L\sqrt n]$ are disjoint. Write $\mathcal J=\{1/(2L)\le z\le2L\}$. Choose $0\le\chi(z)\le1$ equal to one on $[1/L,L]$, zero off $\mathcal J$ and linear in $\log z$ on each transition interval. Set $\mathcal T(y)=y/\sqrt{1+|y|^2}$ and
\begin{equation}\label{e22}
\begin{aligned}
 \alpha(z)&=(3+z^2)/(2+z^2),\qquad \beta(z)=z^2/(2+z^2),\\
 Z&=\chi(z)\left[\alpha(z)\mathcal T(Bv/n)
                   +\beta(z)\mathcal T((C_2:B)/n)\right],\qquad V=v+Z .
 \end{aligned}
\end{equation}

Here $(C_2:B)_i=\sum_{j,l}(C_2)_{ijl} B_{jl}$. The map $\mathcal T$ keeps the correction uniformly bounded. We will estimate the error of removing this truncation when evaluating the leading term.

Write $f_0(y)=\sqrt{|y|^2+n^{-4}}$ and set $K_0=100$. For each unit vector $e$ define the three branches of $\Phi_e$ by
\begin{equation}\label{e23}
\begin{aligned}
 \sigma \le a:\quad &\Phi^{(0)}=\max_{0\le t\le1}
              (t|v|+(1-t^2)H_0/2),\qquad H_0=128,\\
 2a\le \sigma\le A:\quad &\Phi_e^{(1)}=\min\big\{f_0(v)+K_0(1+\sigma),\\
 &\qquad\max\{\Psi_e,f_0(v)-K_0(1+\sigma),f_0(v)/16\}\big\},\\
 2A\le \sigma :\quad &\Phi_e^{(2)}=(1-\delta) f_0(V)+\delta e\cdot V .
 \end{aligned}
\end{equation}

On $[a,2a]$ and $[A,2A]$ interpolate linearly in $\log \sigma$ between adjacent formulas. The function $\Psi_e$ uses the conditional average in \eqref{e17}. On all three intervals,
\begin{equation*}
\Phi_e\ge e\cdot V,\qquad \Phi_e\ge |V|/16 .
\end{equation*}

For the middle upper cutoff use $f_0(v)\ge e\cdot v$. We also have $|\Phi_e^{(1)}-f_0(v)|\le K_0(1+\sigma)$. The final interval gives a positive lower bound $c n^{-2}$ by $\delta<1/4$ and $f_0\ge |V|$.

Write $d\tau=d\sigma /\sigma$. Integrals without limits are over $[\epsilon,\infty)$ with $0<\epsilon\le L$. For $\lambda>0$ put
\begin{equation*}
u=\lambda \sigma,\qquad k=(1+u^2/n)^{-1},\qquad d=u k .
\end{equation*}

Define $\lambda=\lambda(x)$ and $Y$ by
\begin{equation}\label{e24}
\max_{|e|=1}\int \sigma k\Phi_e\,d\tau=\frac n2,\qquad
 Y=\int \sigma k V\,d\tau .
\end{equation}

Neither function in $V,\Phi_e$ depends on $\lambda$. Choosing $e$ in the direction of $Y$ gives $|Y|\le n/2$. The positive lower bound on the last interval implies divergence of the maximum as $\lambda\downarrow0$. Boundedness of the posterior mean implies that for fixed $\epsilon$ the maximum tends uniformly to zero on compact sets of $x$ as $\lambda\uparrow\infty$. Strict monotonicity gives a unique solution.

For every positive $\lambda$ the maximum on the sphere is attained. Locally one can choose the transverse coordinates continuously. Local domination of the Gaussian integrals implies continuous dependence of $\Psi_e$ and its spatial derivatives on direction. All branches are locally Lipschitz on compact sets of $x$ with integrable bounds on their respective intervals. At infinity this follows from $\mathcal D v=I-B$, boundedness of the posterior mean and $k=O(\sigma ^{-2})$. The negative derivative with respect to the logarithmic parameter is $2\int \sigma k(1-k)\Phi_e\,d\tau$, bounded away from zero on compact parameter intervals by the final branch. Thus $\lambda(x)$ and $Y$ are locally Lipschitz.

\begin{lemma}[Differentiating the maximum]\label{lem:derivative}
At a point of differentiability of $\lambda$ choose any maximizing $e$ and put
\begin{equation}\label{e25}
b=\frac{\int \sigma k(1-k)V\,d\tau}{\int \sigma k(1-k)\Phi_e\,d\tau},
 \qquad |b|\le16 .
\end{equation}

For every rank-$n$ orthogonal projection $P$,
\begin{equation}\label{e26}
P:DY\ \ge\
 \int k\left[P:\mathcal D V-\mathcal D_{Pb}\Phi_e\right]d\tau.
\end{equation}
At a tie, $\mathcal D_{Pb}\Phi_e$ denotes the left derivative along $Pb$.
\end{lemma}

\begin{proof}
With $e$ fixed, the corresponding integral in \eqref{e24} attains its upper bound $n/2$ at this point. Its left derivative along $Pb$ is nonnegative, giving
\begin{equation*}
2\left(\int \sigma k(1-k)\Phi_e\,d\tau\right)\partial_{Pb}\log\lambda
 \le \int k \mathcal D_{Pb}\Phi_e\,d\tau .
\end{equation*}

Substitute in the derivative of $Y$. Local domination permits taking left derivatives inside the integral. At a tie the derivative comes from one of the active branches, and our lower bounds hold for each of them. The integral defining $Y$ is differentiable wherever $\lambda$ is differentiable by the same local domination. Rademacher's theorem therefore gives a common full-measure set for all $P$.
\end{proof}

We next integrate the pointwise derivative bound. The resulting inequality separates the error in the choice of scale from the error at each noise level.

Write
\begin{equation*}
\begin{aligned}
 M&=w+kPG,\qquad N=M-v,\qquad \eta_N =\|N\|_2,\qquad m=|v-de|,\\
 \mathcal L&=\|M\|_2^2+d^2-2d\Phi_e
      -2k\mathcal D_{Pb}\Phi_e+2kP:\mathcal D Z .
 \end{aligned}
\end{equation*}

When $\Phi_e$ is interpolated, interpolate $\mathcal L$ with the same weights. Integrating \eqref{e3} from $\epsilon$ to infinity and using \eqref{e21}, \eqref{e24} and \eqref{e26} of Lemma~\ref{lem:derivative} yields
\begin{equation}\label{e27}
i_\epsilon(x)+2P:DY
 \ \ge\ n\log(\sqrt n/\epsilon)+n+
             n(\lambda-1-\log\lambda)+\tfrac n2\log(1+\lambda^2\epsilon^2/n)+\int\mathcal L\,d\tau .
\end{equation}

Indeed $\|w\|_2^2+2kP:\mathcal D v=\|M\|_2^2+n k+d^2$ since $P^2=P$ and $n(2k-k^2)=nk+nk(1-k)=nk+d^2$. Also $\int 2d\Phi_e\,d\tau=n\lambda$ and $\int k\,d\tau=\tfrac12\log(1+n/(\lambda^2\epsilon^2))$. The parameters $b,e,\lambda$ remain fixed across scales.

The constants in $O(\cdot)$ and $\lesssim$ are absolute for all sufficiently large $n$. Retain $M,N,\eta_N ,m$ from \eqref{e27}. In particular $\eta_N =\|N\|_2$ measures the centered error and $m=|v-de|$. We may assume
\begin{equation}\label{e28}
n(\lambda-1-\log\lambda)+\int\mathcal L\,d\tau\le 3L^2.
\end{equation}

Otherwise \eqref{e27} gives \eqref{e15} directly, since Lemma~\ref{lem:angular} gives $\mathcal A(\epsilon)\le3L^2$.
\begin{lemma}[Scale and direction estimates]\label{lem:scale}
Suppose \eqref{e28} holds for a maximizing direction $e$ and a rank-$n$ projection $P$. Then
\begin{equation}\label{e29}
\begin{aligned}
 |\lambda-1|&\lesssim L/\sqrt n,\qquad |b-e|\lesssim L^3/\sqrt n,\\
 \int_{\sigma \le2A}\|M\|_2^2d\tau+
 \int_{\sigma \ge2A}(\eta_N ^2+\delta m^2)d\tau&\lesssim L^2 .
 \end{aligned}
\end{equation}

Here $L=n^{1/16},\ \delta=1/8,\ a=L^{-2},\ A=L$. We restrict all integrals to $\sigma \ge\epsilon$.
\end{lemma}
\begin{proof}

\emph{Step 1 (Bounds for the correction).}

Orthogonal projection in each Gaussian degree in \eqref{e21} gives
\begin{equation*}
|B-kP|\le \eta_N ,\qquad |C_2|\le\sqrt2\,\eta_N ,\qquad |C_3|\le\sqrt6\,\eta_N  .
\end{equation*}

Indeed, the inner product of a symmetric tensor of order $j$ with the Gaussian Hermite tensor of order $j$ has second moment equal to $j!$ times the squared tensor norm. Compare coefficients in $\mathbb E e^{a\cdot G-|a|^2/2}e^{b\cdot G-|b|^2/2}=e^{a\cdot b}$ and sum over output components. Constants and linear functions are orthogonal to both higher degrees.

Write $\Xi =1+\eta_N +m$. On $\mathcal J$ the correction in \eqref{e22} satisfies
\begin{equation}\label{e30}
\begin{aligned}
 |Z|+|\mathcal D Z|&\lesssim (1+\eta_N )/\sqrt n+\Xi ^2/n,\\
 d|Z|+|E:\mathcal D Z|&\lesssim 1+\eta_N +\Xi ^2/\sqrt n
 \quad (|E|_{\rm op}\le20,\ |E|\le20\sqrt n).
 \end{aligned}
\end{equation}

The same bounds hold with $\mathcal T$ replaced by the identity. Indeed, $d\le\sqrt n/2$, $|v|\le d+m$ and $|B|_{\rm op}\le1+\eta_N ,\ |B|\le\sqrt n+\eta_N $. Before truncation the derivatives of the two terms, multiplied by $n$, are
\begin{equation*}
C_2\cdot v+B(I-B),\qquad
 C_3:B+C_2:C_2 .
\end{equation*}

Here $C_2:C_2$ contracts two indices to give a matrix. Bound each tensor contraction by the product of the norms and use the operator norm on one factor of matrix products. This gives the first line, since $|D\mathcal T|_{\rm op}\le1$. Multiplication by $O(\sqrt n)$ gives the second.

\par\smallskip\emph{Step 2 (Preliminary bounds on the three intervals).}

Estimate $\mathcal L_j$ separately on the branches of \eqref{e23}. With $P b$ as the direction of differentiation,
\begin{equation*}
\mathcal D_{Pb}v=(1-k)Pb+\mathbb E[N(G\cdot Pb)] .
\end{equation*}

At small scales $\Phi^{(0)}\le H_0/2+|v|$ and the derivative with respect to $v$ has norm at most $|v|/H_0$. Since $|b|\le16,\ H_0=128$, the mixed term is bounded by $k|v|(1-k+\eta_N )/4$. Completing the square gives
\begin{equation*}
\mathcal L_0\ge c\|M\|_2^2-C(d+d^2+k^2(1-k)^2).
\end{equation*}

On the middle interval every active branch satisfies $\Phi_e^{(1)}\le |v|+C(1+\sigma)$ and $|\mathcal D\Phi_e^{(1)}|\le C(1+\|M\|_2)$ by \eqref{e18} and \eqref{e23}, since $\|w\cdot e\|_2\le\|M\|_2+1$. Thus
\begin{equation*}
\mathcal L_1\ge c\|M\|_2^2-C(1+d^2+d(1+\sigma)).
\end{equation*}

On the last interval put $q=(1-\delta)V/f_0(V)+\delta e$. Its norm is at most one. Expanding gives
\begin{equation}\label{e31}
\begin{aligned}
 \mathcal L_2={}&|v|^2+d^2-2d\Phi_e^{(2)}
 +\|N-k q(G\cdot Pb)\|_2^2\\
 &-2k(1-k)q\cdot Pb-k^2|q|^2|Pb|^2
       +2k(P-q(Pb)^\top ):\mathcal D Z .
 \end{aligned}
\end{equation}

The first three terms $|v|^2+d^2-2d\Phi_e^{(2)}$ are bounded below by
$(1-\delta)(|v|-d)^2+\delta m^2-2d(n^{-2}+|Z|)$. By \eqref{e30} and $\delta=1/8\gg n^{-1/2}$, we can absorb $C \Xi ^2/\sqrt n$ and $C \eta_N $ into the positive terms, leaving
\begin{equation*}
\mathcal L_2\ge c(\eta_N ^2+\delta m^2)-C(k+n^{-2}d+\mathbf1_{\mathcal J}).
\end{equation*}

On $A\le \sigma \le2A$ use $|v|^2+d^2-2d\Phi_e^{(2)}\ge |v|^2/2-C(d^2+n^{-2}d)$ instead. Interpolation preserves the middle bound. The same middle bound applies on $[a,2a]$ by the small-scale estimate.

\par\smallskip\emph{Step 3 (Bounds on the scale parameter $\lambda$).}

Over the entire range $\int d\,d\tau\le\pi\sqrt n/2$ and $\int k^2(1-k)^2d\tau\le1$. On $\sigma \ge2A$ we have $\int k\,d\tau\lesssim 1+\log n+|\log\lambda|$, while $\mathcal J$ has logarithmic length $O(\log n)$. On $\sigma \le2A$ first use $d\le\lambda \sigma,\ d^2\le\sqrt n\,\lambda \sigma /2$ to obtain
\begin{equation*}
n(\lambda-1-\log\lambda)+c\mathcal B
 \le C(L^2+\log n+|\log\lambda|+\lambda\sqrt n\,A).
\end{equation*}

Here $\mathcal B$ denotes the sum of the two integrals in the last line of \eqref{e29}. If $\lambda\notin[1/2,2]$, then $\lambda-1-\log\lambda\ge c(1+\lambda+|\log\lambda|)$, contradicting this estimate for large $n$. Repeating the estimate with $d\le 2\sigma$ reduces the right side to $C(A^2+\log n)\lesssim L^2$. Together with $\lambda-1-\log\lambda\gtrsim(\lambda-1)^2$ this proves the bounds in \eqref{e29} for $\lambda$ and $\mathcal B$.

\par\smallskip\emph{Step 4 (Control of the maximizing direction).}

Put $d\nu=\sigma k(1-k)d\tau$. Then
\begin{equation}\label{e32}
\int d\,d\nu=\frac n{4\lambda}+O(1),\qquad
 \left\|\sigma k(1-k)\right\|_{L^2(d\tau)}\lesssim\sqrt n,\qquad
 \int d\nu\lesssim\sqrt n .
\end{equation}

For the first identity substitute $u=\lambda \sigma$ and integrate directly. Omitting $\sigma <\epsilon\le L$ costs $O(L^4/n)$. The established part of \eqref{e29} yields
$\int m^2d\tau\lesssim L^6$, since at small scales $m\le\|M\|_2+d$. On $\mathcal J$ we also have
\begin{equation*}
\int_{\mathcal J}(1+\eta_N )^2d\tau\lesssim L^2,\qquad
 \int_{\mathcal J}\Xi ^2d\tau\lesssim L^6 .
\end{equation*}

By \eqref{e30} and $\sigma k\lesssim\sqrt n$, $\int |Z|d\nu\lesssim L^2+L^6/\sqrt n$, where we have bounded $\int_{\mathcal J}(1+\eta_N )d\tau$ by $O(L^2)$. Hence the numerator of \eqref{e25} differs from $e\int d\,d\nu$ by at most $O(\sqrt n\,L^3)$. For the denominator use $|\Phi_e^{(2)}-d|\le m+|Z|+n^{-2}$ on the last interval and add $C(1+\sigma)$ on the first two intervals. The latter term has $\nu$-integral $O(A+A^2)$. The denominator thus differs from $\int d\,d\nu$ by an error of the same order. Now \eqref{e32} gives the directional bound in \eqref{e29}.
\end{proof}

\begin{lemma}[Central interval]\label{lem:central}
Assume \eqref{e28}, put $p=|Pe|^2$, and let $\mathcal J=\{1/(2L)\le z=\sigma/\sqrt n\le2L\}$. Then
\[
 \int_{\mathcal J}\mathcal L_2\,d\tau
 \ge \int_{\mathcal J}[-2k(1-k)-pk^2]\,d\tau
       +\tfrac12\log 2-O(L^{-2}).
\]
\end{lemma}
\begin{proof}
We use the bounds of Lemma~\ref{lem:scale} throughout.
\par\smallskip\emph{Step 1 (Transverse projection).}

Retain the notation of \eqref{e21}--\eqref{e32} and assume \eqref{e28}. Put $p=|Pe|^2,\ r=1-p$. Choose a projection $J\le P$ of rank $n-1$ with $Je=0$. When $Pe\ne0$ remove the direction of $Pe$ from $P$. Otherwise remove any one direction. Put
\begin{equation*}
S=N-k e(G\cdot Pe),\qquad g=e\cdot G,\qquad j=n-1.
\end{equation*}

Then $B=k(P-e(Pe)^\top )-\mathbb E S G^\top $, so $e\cdot B e=-\mathbb E (S\cdot e)g$. Define
\begin{equation}\label{e33}
x_1=-\mathbb E (S\cdot e)g,\qquad
 x_2=\frac{\mathbb E[(S\cdot JG)g]}{\sqrt n},\qquad
 x_3=\frac{\mathbb E[(S\cdot JG)(|JG|^2-j-2)]}{\sqrt2\,n}.
\end{equation}

We claim that
\begin{equation}\label{e34}
\|S\|_2^2\ge x_1^2+\frac{3n}{2j}x_2^2+
                   \frac{n^2}{j(j+2)}x_3^2\ge x_1^2+\tfrac32 x_2^2+x_3^2.
\end{equation}

Indeed, the vector-valued Gaussian polynomials $e g$, $g JG$, $e(|JG|^2-j)$ and $JG(|JG|^2-j-2)$ are mutually orthogonal with squared norms $1,j,2j,2j(j+2)$, respectively. The last norm follows from $\mathbb E|JG|^{2a}=j(j+2)\cdots(j+2a-2)$. The second and third polynomials both have inner product $\sqrt n\,x_2$ with $S$. In degree two we can replace $S$ by $w$ and use the full symmetry of $C_2$ in \eqref{e21}. Orthogonal projection onto all four directions proves \eqref{e34}. The third direction accounts for $n x_2^2/(2j)$.

\par\smallskip\emph{Step 2 (The error on the central interval).}

Restrict attention to $\mathcal J=\{1/(2L)\le z=\sigma /\sqrt n\le2L\}$. We use $F\simeq G$ to mean
$\int_{\mathcal J}|F-G|\,d\tau\lesssim L^{-2}$. Multipliers of such estimates will always be uniformly bounded. By \eqref{e29}--\eqref{e32},
\begin{equation*}
\int_{\mathcal J}\Xi ^2\,d\tau\lesssim L^6,\quad
 \int_{\mathcal J}(1+\eta_N )^2\,d\tau\lesssim L^2,\quad
 |k-k_0|+|d/\sqrt n-zk_0|\lesssim L/\sqrt n,\quad d\gtrsim\sqrt n/L .
\end{equation*}

Here $\Xi =1+\eta_N +m$ and $\eta_N =\|N\|_2,\ m=|v-de|$. The last two bounds follow from boundedness of the logarithmic derivatives with respect to scale of the functions $(1+z^2)^{-1}$ and $z/(1+z^2)$, meaning their derivatives with respect to $\log z$.

Start from \eqref{e31}, with $q$ as defined there. By \eqref{e30},
\begin{equation}\label{e35}
|q-e|\lesssim L \Xi /\sqrt n,\qquad
 \|N-k q(G\cdot Pb)\|_2^2\simeq\|S\|_2^2 .
\end{equation}

For the normalization in $f_0$ use $C\min(1,(m+|Z|+n^{-2})/d)$. If $\Xi \le\sqrt n$ then $|Z|\lesssim \Xi $, while for larger $\Xi $ a constant suffices. The integrated error in the second relation is bounded by a constant times
\begin{equation*}
\int_{\mathcal J}(1+\eta_N )(L \Xi +L^3)/\sqrt n\,d\tau
 \lesssim L^5/\sqrt n+L^4\sqrt{\log n}/\sqrt n\lesssim L^{-2}.
\end{equation*}

The estimate holds uniformly for $q$ with $Z$ replaced by $\theta Z$ for $0\le\theta\le1$. Integration along this segment, using $d|Z|\lesssim1+\eta_N +\Xi ^2/\sqrt n$, yields
\begin{equation*}
d\big(\Phi_e^{(2)}-(1-\delta) f_0(v)-\delta e\cdot v\big)
 \simeq d\,e\cdot Z .
\end{equation*}

For the term involving $\Xi ^2/\sqrt n$ use $|q-e|\le2$ directly. Since $P-q(Pb)^\top -J$ has bounded norm and $\int_{\mathcal J}|\mathcal D Z|d\tau\lesssim L^{-2}$, we also have
\begin{equation*}
(P-q(Pb)^\top ):\mathcal D Z\simeq J:\mathcal D Z .
\end{equation*}

\par\smallskip\emph{Step 3 (Differentiation of the two corrections).}

Put $Z_1=Bv/n,\ Z_2=(C_2:B)/n$. In $kJ:\mathcal D Z-d\,e\cdot Z$ we may replace $\mathcal T(Z_i)$ by $Z_i$. Indeed, $|\mathcal T(y)-y|\lesssim|y|\min(1,|y|)$ and $|D\mathcal T(y)-I|_{\rm op}\lesssim\min(1,|y|)$. By \eqref{e30} the error in each replacement is bounded by
\begin{equation*}
C\min(1,|Z_i|)\left(1+\eta_N +\Xi ^2/\sqrt n\right)\lesssim \Xi ^2/\sqrt n .
\end{equation*}

Here the last step uses $\min(1,|Z_i|)\lesssim \Xi /\sqrt n$. To apply \eqref{e30} to the derivative, divide the extra matrix by its operator norm before multiplying it into $J$. The integrated errors are at most $C L^6/\sqrt n=C L^{-2}$.

The two contractions we need are
\begin{equation}\label{e36}
\begin{aligned}
 k J:\mathcal D Z_1-d\,e\cdot Z_1
 &\simeq k_0^2 z\big[z(k_0-x_1)-x_2\big],\\
 k J:\mathcal D Z_2-d\,e\cdot Z_2
 &\simeq k_0^2(z x_2-\sqrt2 x_3).
 \end{aligned}
\end{equation}

Every occurrence of $z,z^2$ on the right is accompanied by the displayed factor $k_0$. We give the expansions to keep track of the dimension dependence.

In $J:\mathcal D Z_1$ the term $(C_2:J)\cdot v/n$ equals $-d x_2/\sqrt n$ up to an error of norm at most $C\eta_N m/\sqrt n$, since $e\cdot(C_2:J)=-\sqrt n\,x_2$. The other term $J:B(I-B)/n$ equals $k(1-k)$ plus $O((1+\eta_N )/\sqrt n+\eta_N ^2/n)$ by expansion using $B=kP+(B-kP)$. Also $d\, e\cdot Z_1$ equals $(d^2/n)x_1$ plus $O((1+\eta_N )m/\sqrt n)$. Substitution into $k_0(1-k_0)=z^2k_0^2$ proves the first line.
In $J:\mathcal D Z_2$ the norm of $J:(C_2:C_2)/n$ is at most $2\eta_N ^2/n$. In $C_3:B$ replace $B$ by $kJ$. After contraction with $J$ and division by $n$ the error is at most $C \eta_N (1+\eta_N )/\sqrt n$. By \eqref{e21}, $C_3:(J\otimes J)=-\sqrt2\,n x_3$. The same substitution in $d\,e\cdot Z_2$ costs at most $C \eta_N (1+\eta_N )/\sqrt n$ and gives the main term $-k(d/\sqrt n)x_2$. This proves the second line.

In these calculations replacing $k,d/\sqrt n$ by $k_0,zk_0$ costs at most $C L(1+\eta_N )/\sqrt n$.

\par\smallskip\emph{Step 4 (Completing three squares).}

For real $x_1,x_2,x_3$,
\begin{equation}\label{e37}
\begin{aligned}
 &x_1^2+\tfrac32 x_2^2+x_3^2+
 2k_0^2\{\alpha z[z(k_0-x_1)-x_2]+\beta(zx_2-\sqrt2 x_3)\}\\
 &\hspace{20mm}\ge
 G_*(z):=\frac{(3+z^2)z^2}{(1+z^2)^3(2+z^2)} .
 \end{aligned}
\end{equation}

Here $\alpha,\beta$ are the bounded coefficients in \eqref{e22}. The difference is a sum of three squares with weights $1,3/2,1$ and respective centers
\begin{equation*}
k_0^2 z^2(3+z^2)/(2+z^2),\quad
 2k_0^2 z/(2+z^2),\quad \sqrt2\, k_0^2 z^2/(2+z^2).
\end{equation*}

Multiply \eqref{e37} by $\chi$ and add $(1-\chi)$ times the nonnegative quadratic form. The cutoff thus preserves a gain of at least $\chi G_*$. Combining \eqref{e31} and \eqref{e34}--\eqref{e36} on $\mathcal J$ gives
\begin{equation}\label{e38}
\int_{\mathcal J}\mathcal L_2\,d\tau
 \ge \int_{\mathcal J}\big[-2k(1-k)-p k^2+\chi G_*(z)\big]\,d\tau
       -O(L^{-2}).
\end{equation}

We dropped $(1-\delta)(|v|-d)^2+\delta m^2$, used integrability of $n^{-2}d$ and applied $|Pb|^2=p+O(L^3/\sqrt n)$ and $q\cdot Pb\le1+O(L^3/\sqrt n)$. Outside $\mathcal J$, for $\sigma \ge A$, use \eqref{e31} directly with the same lower bound after removing the correction and the nonnegative squares. The error still integrates to $O(L^{-2})$ since $\int_{\sigma \ge A} k\,d\tau=O(\log n)$.

Finally,
\begin{equation}\label{e39}
\int_{\mathcal J}\chi G_*(z)\frac{dz}z
 =\tfrac12\log2+O(L^{-2}).
\end{equation}

Under the substitution $y=z^2$ the uncut integrand with respect to $dy$ is
$\tfrac1{2(1+y)}-\tfrac1{2(2+y)}-\tfrac1{2(1+y)^2}+\tfrac1{(1+y)^3}$.
The omitted tails have integrals $O(L^{-2})$ and $O(L^{-4})$.
Combining \eqref{e38} and \eqref{e39} proves the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:local}]
\emph{Step 1 (The active branches at small scales).}

Continue to assume \eqref{e28} and write $p=|Pe|^2,\ r=1-p$. On $a\le \sigma \le 2A$ we have
\begin{equation}\label{e40}
\mathcal L_1\ge -Q(\sigma)-2r-E(\sigma),\qquad
 E(\sigma)\ge0,\quad \int_a^{2A} E(\sigma)\,d\tau\lesssim L^{-2}.
\end{equation}

Intersect every integral with $[\epsilon,\infty)$. First suppose that $\Psi_e$ is active in \eqref{e23}. By \eqref{e29}, on this interval
\begin{equation*}
|1-k|\lesssim A^2/n,\qquad |d-\sigma |\lesssim \sigma L/\sqrt n,\qquad
 |kPb-Pe|\lesssim L^3/\sqrt n.
\end{equation*}

Thus the absolute difference between $\mathcal L_1$ in \eqref{e27} and the left side of \eqref{e19} is at most
\begin{equation*}
C\left[\frac{L^3}{\sqrt n}(1+\|M\|_2)
          +\frac{L}{\sqrt n}\sigma (1+\sigma +\|M\|_2)\right].
\end{equation*}

We used $\|(1-k)PG\|_2=(1-k)\sqrt n$ and \eqref{e18}, respectively. The integral is $O(L^{-2})$, since for instance $\int_a^{2A}\|M\|_2d\tau\lesssim L\sqrt{\log L}$. This proves the desired estimate by \eqref{e19}.

For the remaining active branches we show $\mathcal L_1\ge0$. Write $y=|v|$ and $\eta_N =\|N\|_2$. Using $|b|\le2$ and $d\le2\sigma$ for large $n$, we have for the branch $c f_0(v)+b_0$ with $0<c\le1$,
\begin{equation*}
\mathcal L_1\ge (y-cd)^2+(1-c^2)d^2+\eta_N ^2
               -4c(1-k+\eta_N )-2d(c n^{-2}+b_0).
\end{equation*}

When the lower cutoff $c=1,b_0=-K_0(1+\sigma)$ is active, $f_0(v)\ge K_0(1+\sigma)$. Thus $(y-d)^2$ controls the negative terms.
When the lower cutoff $c=1/16,b_0=0$ is active, $f_0(v)\ge8\mathbb E h(\sigma +g)\ge8/\sqrt{2\pi}$ by $h(\sigma +g)\ge g_+$. The bound $(y-cd)^2+(1-c^2)d^2\ge(1-c^2)y^2$ suffices.
Activity of the upper cutoff $c=1,b_0=K_0(1+\sigma)$ requires $\Psi_e\ge f_0(v)+K_0(1+\sigma)$. By \eqref{e18} we have $\eta_N \ge K_0(1+\sigma)-4-\sigma$, so $\eta_N ^2$ suffices. Here $K_0=100$.

These bounds include every branch selected by a left derivative at a tie.

\par\smallskip\emph{Step 2 (Cancellation of the angular loss).}

On the central interval apply Lemma~\ref{lem:central}.
For $\mathcal L_0$ the preliminary bounds and $\lambda\le2$ cost at most $O(a)$ upon integration over $\sigma \le2a$. On $\sigma \in[a,2a]$ we may also subtract all the nonnegative losses in \eqref{e40}. On $[A,2A]$ the basic loss $2k(1-k)+p k^2$ in \eqref{e31} is at most one, while $1-Q(\sigma)=O(A^{-2})$. Thus $Q(\sigma)+2r+O(A^{-2})$ bounds both losses there. Finally, for $\sigma \ge2A$ retain $p$ in \eqref{e38}. Since $\epsilon\le L$, the last interval and $\mathcal J$ both remain intact for sufficiently large $A$. By \eqref{e39},
\begin{equation}\label{e41}
\begin{aligned}
 -\int\mathcal L\,d\tau
 &\le \int_\epsilon^{2A} Q(\sigma)\frac{d\sigma }\sigma
     +\int_{2A}^\infty(2k-k^2)\frac{d\sigma }\sigma -\tfrac12\log2\\
 &\quad +r\left[2\log(2A/a)-\int_{2A}^\infty k^2\frac{d\sigma }\sigma \right]
       +O(L^{-2}).
 \end{aligned}
\end{equation}

If $\epsilon>a$, the contribution of $2r\,d\tau$ over $[a,2A]\cap[\epsilon,\infty)$ is at most $2r\log(2A/a)$, including when $\epsilon>2a$.
Positivity $Q\ge0$ allows us to extend the first integral down to $\epsilon$ while keeping the improvement from zero to $\epsilon$. Using one direction $e$ and one projection $P$ throughout makes the same $r$ multiply the two integrals at different scales.

Set $K_A=(1+4\lambda^2 A^2/n)^{-1}$. The exact values of the two tail integrals are
\begin{equation}\label{e42}
\int_{2A}^\infty \{2k-k^2,\ k^2\}\frac{d\sigma }\sigma
  =\tfrac12\log(1+n/(4\lambda^2 A^2))\ \mathbin{\pm}\ \tfrac12 K_A,
\end{equation}
with the plus and minus signs respectively. By \eqref{e29} the right side is $\tfrac12\log n-\log(2A)\pm\tfrac12+O(L^{-2})$. The bracket in \eqref{e41} is therefore
$6\log L-7\log L+O(1)$, which is nonpositive for sufficiently large $n$.

\par\smallskip\emph{Step 3 (Evaluation of the constant).}

By \eqref{e20}, \eqref{e41} and \eqref{e42},
\begin{equation}\label{e43}
\begin{aligned}-\int\mathcal L\,d\tau+\int_0^\epsilon Q(\sigma)\frac{d\sigma}{\sigma}&\le
 \log(2A)+\tfrac12\log(2\pi)-\tfrac12\\
 &\quad+\tfrac12\log n-\log(2A)+\tfrac12-\tfrac12\log2+O(L^{-2})\\
 &=\tfrac12\log(\pi n)+O(L^{-2}).\end{aligned}
\end{equation}

Insert \eqref{e43} into \eqref{e27} and use $n(\lambda-1-\log\lambda)\ge0$. By \eqref{e29} and $\epsilon\le L$,
\begin{equation*}
\tfrac n2\log(1+\lambda^2\epsilon^2/n)
  =\epsilon^2/2+O(L^3/\sqrt n+L^4/n)=\epsilon^2/2+O(L^{-2}).
\end{equation*}

This proves \eqref{e15}, including the finite-noise correction $\mathcal A(\epsilon)$. If \eqref{e28} fails, \eqref{e27} already gives a stronger lower bound.
\end{proof}

\section{Stability of the local comparison}

The proof of Lemma~\ref{lem:local} gives more than the bound \eqref{e15}. Define the local deficit
\begin{equation*}
D_* = i_\epsilon+2P:DY-n\log(\sqrt n/\epsilon)-n
       +\tfrac12\log(\pi n)+C_*L^{-2}
\end{equation*}
with the absolute constant $C_*$ large enough that $D_*\ge L^{-2}$.
\begin{lemma}[Recovery of the tangent plane]\label{lem:recovery}
For $0<\epsilon\le1$ there is a smooth matrix field $T$ independent of $P$ such that
\begin{equation}\label{e44}
|T-P|^2+n|DT\,P|^2+
 |2Y-A_\gamma|^2/n+(n-|A_\gamma|)^2/n\lesssim D_* .
\end{equation}

Here $\gamma$ is the prior and $|DT\,P|^2$ sums over all output coordinates and projected input directions.
\end{lemma}
\begin{proof}
\emph{Step 1 (Recovery on the central interval).}
First suppose $D_*\le L^2$. By \eqref{e27} we may use \eqref{e28}. Retain $\delta m^2$ in \eqref{e38}, the coefficient of $r$ in \eqref{e41}, and $n(\lambda-1-\log\lambda)$ in \eqref{e27}. On $1\le z\le2$ we have $\chi=1$, so we may also retain the orthogonal remainder in \eqref{e34} and all three squares of \eqref{e37}. Since the bracket in \eqref{e41} equals $-\log L+O(1)$, we obtain
\begin{equation}\label{e45}
n|\lambda-1|^2+r+\int_{2A}^\infty m^2d\tau
 +\int_1^2\left(\|S-\Pi S\|_2^2+\sum_{i=1}^3|x_i-x_i^*|^2\right)\frac{dz}z
 \lesssim D_* .
\end{equation}

Here $\Pi$ projects onto the four orthogonal polynomials used in \eqref{e34} and $x_i^*$ are the centers following \eqref{e37}. The fixed choice $\delta=1/8$ in \eqref{e23} gives the coefficient of $m^2$ a positive absolute lower bound.

To justify the simultaneous remainders in \eqref{e45}, on $\mathcal J$ denote the last expression in \eqref{e34} by $Q_3(x)$. Subtracting $Q_3(x)$ from $\|S\|_2^2$ leaves at least $\|S-\Pi S\|_2^2$. Completing the square in $Q_3(x)$ and the correction according to \eqref{e37} retains the entire squared displacement from the centers on $1\le z\le2$. The integrated error in \eqref{e35} remains $O(L^{-2})$. On $2A\le \sigma$ the first three terms of \eqref{e31} retain $(1-\delta)(|v|-d)^2+\delta m^2$ after accounting for the correction and $O(n^{-2}d)$. The three remainders therefore coexist.

On $1\le z\le2$ write $\kappa=(1+z^2)^{-1}$, $d_0=\sigma \kappa$, $b_1=x_1^*$, $p_0=\kappa-b_1=2\kappa^2/(2+z^2)$ and $b_2=zp_0=x_2^*$. Put
\begin{equation*}
\xi_z=\|S-\Pi S\|_2+\sum |x_i-x_i^*|+m+\sqrt r+\sqrt n|\lambda-1|+n^{-1/2}.
\end{equation*}

Then $\int_1^2\xi_z^2dz/z\lesssim D_*$. Let $J_0=J$ be the projection in \eqref{e33}. Using $B=k(P-e(Pe)^\top )-\mathbb E SG^\top $ and the quadratic part of $\Pi S$, namely
$\sqrt n x_2[g J_0 G+e(|J_0G|^2-j)/2]/j$, we obtain from the first two Gaussian moments
\begin{equation}\label{e46}
|v-d_0 e|+|B-\kappa P+p_0 ee^\top |+
 \left|C_2+(b_2/\sqrt n)(e_i(J_0)_{ql}+e_q(J_0)_{il}+e_l(J_0)_{iq})_{iql}\right|
 \lesssim \xi_z .
\end{equation}

Here $j=n-1$. Replacing $\sqrt n/(n-1)$ by $1/\sqrt n$ costs $O(1/n)$ in tensor norm.

Choose a smooth radial cutoff $h(v)$ equal to $v/|v|$ on $|v|\ge\sqrt n/4$ and zero on $|v|\le\sqrt n/8$. Choose a matrix function $\mathcal N(B)$ equal to $\sqrt n B/|B|$ on $|B|\ge\sqrt n/8$ and zero on $|B|\le\sqrt n/16$. Use rescalings of fixed smooth cutoffs in the transition regions. Put
\begin{equation*}
A=B+p_0 h(v)h(v)^\top ,\qquad T_z=\mathcal N(A),\qquad
 T=\int_1^2 T_z\frac{dz}{z\log2}.
\end{equation*}

At $v=d_0e$ and $A=\kappa P$ both functions are in their explicit normalization regions. The first two derivatives of $\mathcal N$ have operator norms $O(1)$ and $O(1/\sqrt n)$. For $h$ divide both bounds by $\sqrt n$. Thus $|T_z-P|\lesssim\xi_z$. By $\mathcal D v=I-B$ and \eqref{e46},
\begin{equation*}
(\mathcal D h)P=(1-\kappa)J_0/d_0+O(\xi_z/\sqrt n).
\end{equation*}

Indeed, replace $P$ by $J_0+ee^\top $ at cost $O(\sqrt r)$. The change in $h'$ times $O(\sqrt n)$ is still $O(\xi_z/\sqrt n)$. By $p_0(1-\kappa)/d_0=b_2/\sqrt n$ two terms in $(\mathcal D A)P$ cancel, leaving
$u\mapsto -(b_2/\sqrt n)(e\cdot u)P$ with an error of Frobenius norm $O(\xi_z)$. The derivative $\mathcal N'$ at $\kappa P$ annihilates the radial map, so $|(\mathcal D T_z)P|\lesssim\xi_z$. At fixed $z$ we have $\mathcal D=\sigma D_x$ with $\sigma =z\sqrt n$ on $1\le z\le2$. Jensen's inequality for the normalized logarithmic average gives
\[
 n|DT\,P|^2\le\int_1^2\frac{n}{\sigma^2}|(\mathcal D T_z)P|^2\frac{dz}{z\log2}
 \lesssim\int_1^2\xi_z^2\frac{dz}{z}\lesssim D_*.
\]
The same averaging for $T_z-P$ proves the first bound in \eqref{e44}.

\par\smallskip\emph{Step 2 (Comparison with the ball response).}

By \eqref{e45} we have $\int_1^2|v-d_0e|^2 dz/z\lesssim D_*$. Also
$2\int_0^\infty \sigma kd\,d\tau=n/\lambda$. On $\sigma \ge2A$ use $\|\sigma k\|_{L^2(d\tau)}\lesssim\sqrt n$ and \eqref{e45} to control $v-de$. On $\sigma \le2A$ the corresponding integral is $O(L^2)$ by \eqref{e29}. By \eqref{e30} the integral of the correction is bounded by
$C\sqrt n[L\sqrt{\log n}/\sqrt n+L^6/n]$. Thus
\begin{equation}\label{e47}
|2Y-ne|^2/n+\int_1^2|v-d_0e|^2\,dz/z\lesssim D_* .
\end{equation}

For $L^2<D_*\le c_0 n$ choose a sufficiently small absolute constant $c_0$. In the scale bound leading to \eqref{e29} replace $L^2$ on the right by $L^2+D_*$. By \eqref{e27} and the preliminary bounds we still obtain $1/2\le\lambda\le2$ and
$n|\lambda-1|^2+\mathcal B\lesssim D_*$. Since $\delta=1/8$ the preceding integral estimates continue to hold, and the correction divided by $\sqrt n$ costs at most $C[(\log n+\sqrt{D_*\log n})/\sqrt n+(D_*+\log n)/n]$. Here $|B-kP|\le\eta_N$ and $|C_2|\le\sqrt2\,\eta_N$. By the cutoff derivative bounds,
$|T_z-P|+|(\mathcal D T_z)P|\lesssim 1+\eta_N+\sqrt n|\lambda-1|$.
If $D_*>c_0 n$, absorb $C(\lambda\sqrt n A+|\log\lambda|)$ directly in the proof of \eqref{e29} to obtain $\mathcal B\lesssim D_*+n$. Then $|T_z|\lesssim\sqrt n$, $|(\mathcal D T_z)P|\lesssim 1+\eta_N$ and the two length bounds imply \eqref{e44} without using \eqref{e47}.

Apply the preceding estimates to the uniform ball of radius $n$ and its fixed projection. Mollify the field in \eqref{e15} and integrate. Twice the integrated divergence is at most $n$. Since $i_\epsilon$ in $D_*$ is continuous, we may let the mollification radius tend to zero and use \eqref{e14} and Stirling's formula to obtain
$\limsup_{\epsilon\downarrow0}\int D_*\,d\rho_B\lesssim L^{-2}$.
To transfer the estimate to the plane, convolve the continuous quantity
$\int_1^2 (|v|-d_0)^2dz/z$ together with the right side of the bound. When $D_*>c_0 n$ this quantity is bounded by $C n$ on the unit neighborhood of the ball since the support radius is $n$. Since $\rho_B(n-|x|)^2\le2$, the derivative bound preceding \eqref{e10} gives
\begin{equation*}
\int_{\sqrt2}^2|\phi_{\sigma ^2}(n)-d_0|^2\,dz/z\lesssim L^{-2}.
\end{equation*}

Returning to an arbitrary prior, we use $\mathcal{Q}_t(\phi_t(n)e)=ne$, the Lipschitz bound $2\sqrt t$ and \eqref{e47} to obtain $|A_\gamma-ne|^2/n\lesssim D_*$. This proves \eqref{e44}.
\end{proof}

We now apply Lemma~\ref{lem:recovery} to a sequence that would violate Proposition~\ref{prop:weighted}.

Suppose that for a sufficiently large absolute $c$ and fixed $K$ there is no positive constant and dimension threshold for which \eqref{e2} holds. We can then choose a sequence with $n\to\infty$ and $\epsilon_n\downarrow0$ such that
\begin{equation}\label{e48}
J_c<\epsilon_n\min(1,U+H+M_f+nE).
\end{equation}

We allow $U=0$ for now. Apply \eqref{e15} to the constant density, first mollifying and then sending $\epsilon\downarrow0$. Using \eqref{e14} and
$\log\Gamma(1+n/2)-(n/2)\log(n/(2e))=\tfrac12\log(\pi n)+O(1/n)$ gives
$n\log R\ge -C L^{-2}$.
For general weights set $\gamma=X_\#\mu$. Fix $\epsilon>0$ and write $Y^\epsilon,D_*^\epsilon$ for the corresponding field and deficit. Convolve in the ambient variable with a nonnegative smooth approximate identity $\chi_h$ at fixed projection, and only then evaluate at $(X,P)$. Put
\[
 d_{\epsilon,h}=\mu[(\chi_h*D_*^\epsilon)(X,P)],\qquad
 Y_{\epsilon,h}=\chi_h*Y^\epsilon .
\]
The common exceptional set in Lemma~\ref{lem:local} permits every fixed projection in the convolution. By Jensen's inequality and \eqref{e44},
\[
 \mu|2Y_{\epsilon,h}-\chi_h*A_\gamma|^2\le Cn d_{\epsilon,h}.
\]
As $h\downarrow0$, the mollifications of $A_\gamma$ and $i_\epsilon$ converge uniformly on the compact image. Thus $\mu|Z_f|^2\le4E$ gives
\[
 \big|\mu[(2Y_{\epsilon,h}-A_\gamma)\cdot Z_f]\big|
 \le C\sqrt{nE d_{\epsilon,h}}+o_{h\downarrow0}(1).
\]
Apply \eqref{e14} to $2Y_{\epsilon,h}$, whose length is at most $n$. Substitution in the definition of the deficit, using $\mu\log m_f=H+M_f$ and Stirling's formula, yields
\begin{equation*}
\begin{aligned}d_{\epsilon,h}+M_f+H/2+cnE
 &\le J_c+C L^{-2}+C\sqrt{nE d_{\epsilon,h}}\\
 &\quad+\mu|e_{\epsilon^2}(X)-e_0|+o_{h\downarrow0}(1).\end{aligned}
\end{equation*}

Absorb half of $d_{\epsilon,h}$ by Young's inequality and then the resulting multiple of $nE$ by taking $c$ sufficiently large. For each fixed immersion take the upper limit first as $h\downarrow0$, then as $\epsilon\downarrow0$. The last two errors vanish in this order by \eqref{e14}. With $\mathcal D_*=\limsup_{\epsilon\downarrow0}\limsup_{h\downarrow0}d_{\epsilon,h}$, \eqref{e48} now gives $\mathcal D_*+M_f+H+nE=o(1)$ along the sequence. For fixed $\epsilon$ the field $T$ in \eqref{e44} is smooth. Applying \eqref{e9} to its entries gives
\[
 \begin{aligned}
 \mu|P-\mu P|^2&\le\mu|P-\mu T|^2\\
 &\le 2\mu|P-T|^2+Kn\,\mu|DT\,P|^2 .
 \end{aligned}
\]
Convolve the estimate \eqref{e44} of Lemma~\ref{lem:recovery} at fixed projection as above. Continuity of $T$, $DT$ and $A_\gamma$ allows passage to the limit on the left as $h\downarrow0$. Taking the upper limit in $\epsilon$ then gives
\[
 \mu|P-\mu P|^2\lesssim(1+K)\mathcal D_*,
 \qquad
 \mu(n-|A_\mu|)^2/n\lesssim\mathcal D_* .
\]
Set $\bar P=\mu P$. For every rank-$n$ orthogonal projection $P'$, the choice of $P_0$ gives $\operatorname{tr}(P'\bar P)\le\operatorname{tr}(P_0\bar P)$. Taking $P'=P(p)$ and integrating in $p$ yields
\[
 \operatorname{tr}(\bar P^2)=\mu[\operatorname{tr}(P\bar P)]\le\operatorname{tr}(P_0\bar P).
\] Hence
$U=n-\operatorname{tr}(P_0\mu P)\le n-\operatorname{tr}((\mu P)^2)=\mu|P-\mu P|^2$.
Together with the second bound this proves
\begin{equation}\label{e49}
U+H+M_f+nE=o(1),\qquad |A_\mu|/n\longrightarrow1
 \quad\text{in }\mu\text{-probability}.
\end{equation}

\section{The backward heat equation on a fixed plane}

To compare the remaining error with $U$, fix a plane and evolve the reference coordinates on it. The following identity expresses the excess estimation error as an integral of two squares.

Time $t$ denotes variance. Write $H_t$ for convolution with the centered Gaussian $\gamma_{tI}$ in the dimension of its argument. Let $1\le n\le D$ and let $Q:\mathbb R^D\to\mathbb R^n$ satisfy $QQ^\top =I_n$. For a bounded convex body $\Omega_0 \subset\mathbb R^n$ with nonempty interior, define
\begin{equation*}
V_t=-\log H_t(\mathbf1_{\Omega_0} /|\Omega_0 |),\qquad
 g_t=\nabla V_t,\qquad K_t=D^2 V_t,\qquad
 u_t(z)=z-tg_t(z).
\end{equation*}

Thus $u_t$ is the posterior mean for the uniform reference prior under Gaussian noise of variance $t$. The Hessian $K_t$ is unscaled. By \eqref{e4} we have $0<K_t\le I/t$.

Let $a_t:\mathbb R^D\to\mathbb R^n$ be uniformly bounded estimators, smooth in $(t,y)$, with all spatial derivatives uniformly bounded on compact subintervals of positive time. Write
\begin{equation*}
\mathcal D=\partial_t+\Delta_y/2,\qquad
 b_t(y)=(Qy-a_t(y))/t .
\end{equation*}

\begin{proposition}[Backward equation and pointwise risk]\label{prop:heat}
Among maps with $T_t(y)-Qy$ uniformly bounded, the following equation has a unique smooth solution, given by the integral formula on the right.
\begin{equation}\label{e50}
\mathcal D T_t=g_t(T_t)-b_t,\qquad
 T_t=Qy+t\int_t^\infty H_{r-t}\!\left[u_r(T_r)-a_r\right]\frac{dr}{r^2}.
\end{equation}

Write $J_t=D_y T_t$ and use the Frobenius inner product and norm for matrices unless otherwise specified. Set
\begin{equation*}
W_t=Q:J_t-V_t(T_t),\qquad
 L_t=|\mathcal D T_t|^2+
             |K_t(T_t)^{1/2}(J_t-Q)|^2 .
\end{equation*}

For each $x\in\mathbb R^D$ put $Y_t=x+B_t$, where $B$ is standard Brownian motion in dimension $D$. The expectation $\mathbb E_x$ averages only over the noise. Then
\begin{equation}\label{e51}
\mathcal D W_t=\tfrac12|b_t|^2-Q:D_y b_t-\tfrac12 L_t .
\end{equation}
\begin{equation}\label{e52}
\begin{aligned}
 &\frac12\int_s^\infty \mathbb E_x|Qx-a_t(Y_t)|^2\frac{dt}{t^2}
   +\frac n2\log(2\pi\mathrm e s)+\mathbb E_x W_s(Y_s)-n\\
 &\qquad=\frac12\int_s^\infty \mathbb E_x L_t(Y_t)\,dt
      \qquad(s>0).
 \end{aligned}
\end{equation}

For fixed $s$ the right side of \eqref{e52} vanishes at one point if and only if there exists $c\in\mathbb R^n$ such that for all $t\ge s$ and all $y$,
$a_t(y)=u_t(Qy+c)-c$. In this case it vanishes everywhere.
\end{proposition}

\begin{proof}

\emph{Step 1 (Derivation of the identities).}
Gaussian convolution gives $2\partial_t V_t=\operatorname{tr} K_t-|g_t|^2$. In the next calculation we evaluate the potential and its derivatives on the right at $T_t$. The chain rule yields
\begin{equation*}
\mathcal D(Q:J_t)=Q:K_t J_t-Q:D_y b_t,\qquad
 \mathcal D V_t(T_t)=\tfrac12(\operatorname{tr}K_t-|g_t|^2)
       +g_t\cdot(g_t-b_t)+\tfrac12 K_t:J_tJ_t^\top .
\end{equation*}

Completing the square with $QQ^\top =I$ gives \eqref{e51}. With $x$ fixed, Gaussian integration by parts gives
\begin{equation*}
\mathbb E_x (|b_t|^2-2Q:D_y b_t)(Y_t)
       =\mathbb E_x|Qx-a_t(Y_t)|^2/t^2-n/t .
\end{equation*}

Differentiating $\mathbb E_x W_t(Y_t)$ amounts to taking the expectation of $\mathcal D W_t$. The estimates below justify this calculation on compact intervals of positive time and give $J_t=Q+O(t^{-1/2})$ as $t\to\infty$. If $\Omega_0 \subset B_A(0)$, then
\begin{equation*}
\left|V_t(z)-\tfrac n2\log(2\pi t)-|z|^2/(2t)\right|
 \le A|z|/t+A^2/(2t).
\end{equation*}

Hence $\mathbb E_x W_t(Y_t)+\tfrac n2\log(2\pi\mathrm e t)\to n$. Integrate first to a finite upper limit. The risk has an integrable tail and $L_t\ge0$, so passage to the limit gives \eqref{e52}.

If the right side vanishes, positivity of the density, continuity and $K_t>0$ imply $J_t=Q$ and $\mathcal D T_t=0$. Thus $T_t=Qy+c$, and \eqref{e50} gives the asserted estimator. Conversely, substitution and uniqueness for the backward problem from infinity prove the claim.

\par\smallskip\emph{Step 2 (Bounded displacement).}

Write $F_t=T_t-Qy$. If $\mathcal D T_t=g_t(T_t)-b_t$, then
\begin{equation*}
\mathcal D (F_t/t)=(a_t-u_t(T_t))/t^2 .
\end{equation*}

Integrate along the heat semigroup on $[t,L]$ with terminal value $H_{L-t}F_L/L$. For a bounded solution one may first stop Brownian motion at the boundary of a large ball and pass to the limit since the forcing is bounded on this interval. Letting $L\to\infty$ gives \eqref{e50}, whose right side yields $|F_t|\le A+\sup|a|$.

Differentiation of the posterior mean gives $D u_t=\operatorname{Cov}(Z\mid Z+\sqrt t G=z)/t$, where $Z$ is uniform on $\Omega_0 $. Hence $\|D u_t\|_{\rm op}\le\min(1,A^2/t)$. On $t\ge t_0$ the integral operator in \eqref{e50} is a contraction on bounded continuous displacements $F$ with constant at most $A^2/(2t_0)$ for sufficiently large $t_0$. On $[s,t_0]$ continue backwards in steps using the terminal value already determined. On each interval $[a,b]$ the unknown part contributes a Lipschitz constant at most $t\int_t^b r^{-2}\,dr=1-t/b\le1-a/b<1$. Since $s>0$ is arbitrary, uniqueness on each interval gives compatible solutions.

\par\smallskip\emph{Step 3 (Smoothness).}

The first spatial derivative of the convolution satisfies $\|D H_v f\|_\infty\le C_D v^{-1/2}\|f\|_\infty$, giving
\begin{equation*}
\|D_y F_t\|_\infty \le C t\int_t^\infty(r-t)^{-1/2}r^{-2}dr=C'/\sqrt t .
\end{equation*}

Regularity constants here may depend on dimension. To obtain higher derivatives on a compact interval of positive time, extend it slightly to the right and smooth the bounded continuous terminal value there by the heat semigroup. Near $t$ put one derivative on the heat kernel and the others on the integrand. Moments of the bounded support control all spatial derivatives of the posterior mean, so induction applies. Time differentiation of the finite-interval formula gives the equation, and further local differentiation gives smoothness. This also yields the required polynomial growth bounds for \eqref{e51} on compact intervals of positive time.
\end{proof}

\section{Comparison of two planes}

The backward equation uses a fixed plane. We now compute the divergence on a second plane and isolate the terms that depend on their relative position.

Let $D\ge n\ge2$ and let $Q:\mathbb R^D\to\mathbb R^n$ satisfy $QQ^\top =I$. Fix
$P_0=Q^\top Q,\ N_0=I-P_0$. The reference body is the ball of radius $n$. Let $m_t$ be the Gaussian posterior mean for an arbitrary compactly supported prior $\gamma$, with noise variance $t$. Apply Proposition~\ref{prop:heat} to solve \eqref{e50} with $a_t=Qm_t$ and retain the notation $V_t,g_t,K_t,T_t,J_t,\mathcal D$. At $x$ set $Y_t=x+\sqrt t G$, where $G$ is standard Gaussian and $\mathbb E$ averages only over the noise. Write
\begin{equation*}
w_t=(x-m_t(Y_t))/\sqrt t,\quad B_t=J_t(Y_t)-Q,\quad
 i_{\sqrt s}(x)=\tfrac12\int_s^\infty \mathbb E |w_t|^2\,dt/t .
\end{equation*}

The last identity follows from \eqref{e3}. The formulas below also apply to any estimator $m_t$ satisfying the regularity and boundedness assumptions of \eqref{e50} if we define $i$ by the right side.

For any other orthogonal projection $P$ of rank $n$ write $N=I-P,\ \theta=\operatorname{tr}(P N_0)=|QN|^2$. Define the fields
\begin{equation}\label{e53}
\begin{gathered}
 a=t/(n+t),\quad k=1-a,\quad j=-\log(a)/k,\quad
 d=j-1,\quad z=a j,\quad \alpha=1-z,\\
 F_s(x)=\mathbb E T_s(Y_s),\qquad
 W_s(x)=\int_s^\infty k\sqrt t\,\mathbb E N_0 w_t\,dt/t,\qquad
 \widetilde Z_s=Q^\top F_s+W_s .
 \end{gathered}
\end{equation}

We suppress the time dependence of $a,k,j,d,z,\alpha$. The fields are smooth for $s>0$, and we may differentiate $W_s$ directly under the heat convolution. For the posterior mean $m_t$ we have $|F_s|\le n+o(1)$ uniformly on $\operatorname{supp}\gamma$ by the integral formula in \eqref{e50} and the argument below. Compactness gives, for every fixed radius $\eta>0$, $\inf_{x\in\operatorname{supp}\gamma}\gamma(B_\eta(x))>0$.

Evaluate all the following quantities at $x,P$. In what follows evaluate $K_t$ at $T_t(Y_t)$ and $\mathcal D T_t$ at $Y_t$. Write $H_t=QN:\mathbb E B_t$ and define
\begin{equation*}
\begin{aligned}
 A_s&=\int_s^\infty\mathbb E|\sqrt t\,\mathcal D T_t+\alpha QNG|^2\,dt/t,\\
 S_v&=\int_s^\infty\mathbb E|N_0(w_t+kPG)|^2\,dt/t,\\
 \Psi_s&= i_{\sqrt s}(x)+\tfrac n2\log(2\pi\mathrm e s)
                 +P:D \widetilde Z_s-\mathbb E V_s(T_s(Y_s))-n .
 \end{aligned}
\end{equation*}

\begin{proposition}[Two-plane comparison]\label{prop:planes}
We have the pointwise identity
\begin{equation}\label{e54}
\begin{aligned}
 2\Psi_s={}& S_v+A_s
    +\int_s^\infty \left[t\,\mathbb E|K_t^{1/2} B_t|^2
                  -2 a d\, H_t +a d^2\theta\right]dt/t\\
 &\quad -2z(s)H_s-\left(2z+a-a j^2\right)(s)\,\theta .
 \end{aligned}
\end{equation}

In particular, when $K_t=(n+t)^{-1}I$ the bracket equals $a\,\mathbb E|B_t-d QN|^2$.
\end{proposition}

\begin{proof}
We use $P^\top=P=P^2$, $N=I-P$, and $\operatorname{tr}(PN_0)=\operatorname{tr}(NP_0)=\theta$. First add the normal risk $\int_s^\infty\mathbb E|N_0 w_t|^2dt/(2t)$ to \eqref{e52}. Replacing $Q:J_s$ by $QP:J_s$ gives twice the difference as $-2\theta-2H_s$. Differentiation of $B_t$ along the heat semigroup and Gaussian integration by parts yield
\begin{equation*}
t H_t'=\mathbb E[\sqrt t\,\mathcal D T_t\cdot QNG],\qquad H_\infty=0 .
\end{equation*}

Also $P:D W_s=\int_s^\infty k\mathbb E[N_0(w_t+PG)\cdot N_0 PG]dt/t$. Thus we can include $-2H_s$ from twice the difference in the first square to obtain
\begin{equation*}
2\Psi_s=-2\theta+S_v+
 \int_s^\infty\left[
  \mathbb E|\sqrt t\,\mathcal D T_t+ QNG|^2+
  t\,\mathbb E|K_t^{1/2}B_t|^2-a^2\theta\right]dt/t .
\end{equation*}

Changing the coefficient of $QNG$ to $\alpha$ requires adding back $2z t H'_t+(2z-z^2)\theta$. Integration by parts with $t z'=a d$ gives \eqref{e54}, where we use
\begin{equation*}
t(2z+a-a j^2)'=2z-z^2-a^2-a d^2,\qquad
 (2z+a-a j^2)(0+)=0,\quad(2z+a-a j^2)(\infty)=2 .
\end{equation*}

These scalar identities follow directly from $t a'=a k,\ t j'=z-1$. One can first truncate at $t=L$ and then use $B_L=O(L^{-1/2})$, \eqref{e52} and $d,\alpha=O(n/t)$ to pass to infinity.
\end{proof}

To bound the length of $F_s$ on the support, average \eqref{e50} over $Y_s$. The integral involving $u_r$ has norm at most $n$. The remainder is
$s\int_s^\infty Q\,\mathbb E(x-m_r(x+\sqrt rG))dr/r^2$.
The expected error of the posterior mean tends to zero as $r\downarrow0$ uniformly on the compact support. Indeed, fix $\eta>0$. On $|\sqrt rG|<\eta/4$ compare Gaussian likelihoods at distances from $x$ greater than $\eta$ and less than $\eta/4$, using the uniform lower bound on the mass of small balls. The remainder is therefore $o(1)$.

In Proposition~\ref{prop:planes} take $0<s<n$ and set
\begin{equation*}
I_{\rm tail}=\int_{2n}^\infty\mathbb E|B_t-d QN|^2\,dt/t,\qquad S_h=A_s+I_{\rm tail} .
\end{equation*}

\begin{lemma}[Coarse and refined lower bounds]\label{lem:lower}
There is an absolute constant $b>0,C<\infty$ such that
\begin{equation}\label{e55}
2\Psi_s\ge S_v+b S_h-C\theta .
\end{equation}

For each $\eta>0$ we can choose $\delta>0,\ n_0$ and $\sigma>0$ so that whenever
\begin{equation*}
n\ge n_0,\quad s/n\le\sigma,\quad |F_s|\ge(1-\delta)n,\quad
 S_h+\theta\le\delta n
\end{equation*}
we have
\begin{equation}\label{e56}
2\Psi_s\ge S_v+b S_h-\eta\theta .
\end{equation}

The constant $b$ is the same in both bounds.
\end{lemma}

\begin{proof}

\emph{Step 1 (Removing the Hessian weight).}
Write $D_t=\mathcal D T_t(Y_t)$. We have $0\le\alpha\le1$, with tail $O(n/t)$ at large times. The squares defined in \eqref{e54} and the bound $\mathbb E QNG=0$ give
\begin{equation*}
\begin{gathered}
 \int_s^\infty\mathbb E|D_t|^2dt\lesssim S_h+(1+\log(n/s))\theta,\qquad
 |\mathbb E T_t(Y_t)-F_s|^2\le (t-s) A_s,\\
 \int_s^{L n}\|\mathcal D T_t(Y_t)\|_2\,dt
       \le C_L\sqrt{n(S_h+\theta)}\qquad(L\ge4).
 \end{gathered}
\end{equation*}

In the second line apply Cauchy--Schwarz to the first term and integrate $t^{-1/2}$ for the term $\alpha QNG/\sqrt t$ added back.  Realize $Y_t$ on one Brownian path and choose $r\in[L n,2L n]$ with $\mathbb E|B_r|^2\lesssim I_{\rm tail}+\theta$. By the Gaussian Poincar\'e inequality the mean square of $T_r(Y_r)-\sqrt r QG-F_s$ is at most $C_L n(S_h+\theta)$. On $[t,r]$ apply It\^o's formula to $T_t(Y_t)-Q(Y_t-x)$. Use conditional expectation to bound the initial value and the It\^o isometry to bound the martingale term. This gives
\begin{equation}\label{e57}
\sup_{s\le t\le Ln}\mathbb E|T_t(Y_t)-\sqrt t QG-F_s|^2
       +\int_s^{Ln}\mathbb E|B_t|^2dt
       \le C_L n(S_h+\theta).
\end{equation}

Integrating the formula for $H'_t$ up to $r$ with $L=4$ fixed gives
\begin{equation*}
|H_s|\lesssim
 (1+\log(n/s))\theta+
     \sqrt{1+\log(n/s)}\sqrt{\theta S_h}.
\end{equation*}

Thus the sum of the absolute values of the two endpoint terms in \eqref{e54} is at most $\varepsilon(s/n)(S_h+\theta)$, where $\varepsilon$ is bounded and tends to zero. For \eqref{e55}, Young's inequality also lets us make the coefficient of $S_h$ in the endpoint bound arbitrarily small at the cost of a constant multiple of $\theta$.

\par\smallskip\emph{Step 2 (Small and large variances).}

Denote the bracket in \eqref{e54} by $L_t$. By \eqref{e57}, for $0<\tau<1$,
\begin{equation*}
\int_s^{\tau n} 2 a d\, |H_t|\,dt/t
     \lesssim \sqrt{\tau}(1+|\log\tau|)\sqrt{\theta(S_h+\theta)}
\end{equation*}
with empty intervals contributing zero. For the upper tail starting at $Ln$, use $tK_t\ge I/2$ and complete the square to obtain
\begin{equation*}
L_t\ge \tfrac18\mathbb E|B_t-d QN|^2-Cd^2\theta,\qquad t\ge2n.
\end{equation*}

Here $\int_{Ln}^\infty d^2dt/t=O(L^{-2})$. Apply \eqref{e57} up to $2n$, bounding the cross term there by $C\sqrt{\theta(S_h+\theta)}$, and use the latter estimate on $[2n,\infty)$. Choosing the coefficient in Young's inequality gives \eqref{e55}.

\par\smallskip\emph{Step 3 (A refined estimate at intermediate variances).}

On $[\tau n,Ln]$ first fix $\tau,L$. If $|y|^2\ge (1-\epsilon)n(n+t)$ and $0<\epsilon<1/2$, then
\begin{equation}\label{e58}
tK_t(y)\ge [a-C_\tau(\epsilon+1/n)] I .
\end{equation}

Indeed, the Gaussian truncated to the ball has mean $q y$, with $0\le q\le1$. Each transverse covariance eigenvalue equals $t q$ by differentiation of the mean and the transverse formula for \eqref{e5}. The second moment gives
$q^2|y|^2+(n-1)tq\le n^2$. At $|y|^2=n(n+t)$, replacing $n-1$ by $n$ gives a quadratic with positive root $k$. Substituting $q=k$ and comparing slopes gives $q\le k+C_\tau(\epsilon+1/n)$. The radial Hessian eigenvalue dominates the transverse one, proving \eqref{e58}.

Choose $\delta$ sufficiently small relative to $\epsilon$. By \eqref{e57} and the variance of a noncentral Gaussian squared norm, the argument of \eqref{e56} satisfies
\begin{equation*}
\sup_{\tau n\le t\le Ln}
 \Pr\{|T_t(Y_t)|^2<(1-\epsilon)n(n+t)\}
       \le C_{\tau,L,\epsilon}(\delta+1/n)=:p .
\end{equation*}

Indeed, $|F_s+\sqrt t QG|^2$ has mean $|F_s|^2+nt$ and variance $4t|F_s|^2+2nt^2$. Apply Chebyshev's inequality with relative tolerance $\epsilon/8$, then use \eqref{e57} to exclude a length error exceeding $c\epsilon n$.

On the good event substitute \eqref{e58} to bound the integrand in $L_t$ from below by
$a |B_t-d QN|^2-C_\tau(\epsilon+1/n)|B_t|^2$. On the exceptional event retain the nonnegative terms, losing only $2ad\sqrt\theta |B_t|$. For the exceptional event in $t\ge2n$ we may also complete the square sample by sample as in the large-time estimate, retaining $\tfrac18|B_t-d QN|^2$ at cost $Cd^2\theta$. By \eqref{e57} and Cauchy--Schwarz,
\begin{equation*}
\int_{\tau n}^{Ln} L_t\,dt/t
 \ge\tfrac18\int_{2n}^{Ln}\mathbb E|B_t-d QN|^2dt/t
        -C_{\tau,L}(\epsilon+1/n+\sqrt p)(S_h+\theta).
\end{equation*}

Choose $\tau$ small and $L$ large, then $\epsilon,\delta$ small, and finally $n$ large and $s/n$ small. This bounds the total error from the three intervals and the endpoints by $\min(\eta,1/32)(S_h+\theta)$. Taking a common $b$ proves \eqref{e56}.
\end{proof}

Continue to fix $s\in(0,n)$ and $x$. Write $v_t=N_0(w_t+kPG)$, $W=W_s$,
\begin{equation*}
h_t=k\sqrt{t/n},\qquad
 R_v=S_v-|W|^2/n,\qquad I=[2n,4n] .
\end{equation*}

\begin{lemma}[Normal decomposition]\label{lem:normal}
Extend $v_t$ by zero on $t<s$. Then
\begin{equation}\label{e59}
R_v=\int_0^\infty\mathbb E|v_t-h_t W/\sqrt n|^2dt/t,\qquad
 S_v\lesssim R_v+\int_I\mathbb E|N_0 w_t|^2dt/t .
\end{equation}

\end{lemma}
\begin{proof}
In the space with squared norm $\int_0^\infty\mathbb E|\cdot|^2dt/t$, the scalar function $h_t$ has norm one. Since $\mathbb E PG=0$, the coefficient of $v_t$ along $h_t$ is
$\int_0^\infty h_t\mathbb E v_t\,dt/t=W/\sqrt n$ by \eqref{e53}. The Pythagorean identity gives the first assertion. On $I$, use $\mathbb E v_t=\mathbb E[N_0w_t]$ and Jensen's inequality to obtain
\[
 \begin{aligned}
 |h_tW/\sqrt n|^2
 &\le 2|\mathbb E v_t-h_tW/\sqrt n|^2+2|\mathbb E v_t|^2\\
 &\le 2\mathbb E|v_t-h_tW/\sqrt n|^2+2\mathbb E|N_0w_t|^2 .
 \end{aligned}
\]
Integrating over $I$ and using $\int_I h_t^2\,dt/t=2/15$ gives
\[
 \frac{2}{15}\frac{|W|^2}{n}\le 2R_v+2\int_I\mathbb E|N_0 w_t|^2\,dt/t .
\]
Add $R_v$ to the resulting bound for $|W|^2/n$.
\end{proof}

The rescaling below requires a differentiable upper bound for $|W|^2/n$ whose derivative can be estimated in the directions of $P$.

\begin{lemma}[Smooth majorant]\label{lem:majorant}
For every $\zeta\in(0,1)$ there is a smooth nonnegative function $D_s$ independent of $P$ such that simultaneously for all projections of rank $n$,
\begin{equation}\label{e60}
|W|^2/n\le D_s\le |W|^2/n+\zeta S_v,\qquad
 |P\nabla D_s|\le C_\zeta(S_v+\theta)/\sqrt n .
\end{equation}
The constant $C_\zeta$ depends only on $\zeta$.
\end{lemma}

\begin{proof}
Choose a large integer $J$. Keep $[2^{-J}n,2^J n]$ as one interval and partition each tail dyadically. Let $W_i$ denote the contribution to \eqref{e53} from each interval $I_i$, put $S_i=\int_{I_i}\mathbb E|v_t|^2dt/t$ and choose weights $p_i>0$ summing to one. On the two tails assign intervals with endpoints in units of $n$ given by $2^j,2^{j+1}$ or $2^{-j-1},2^{-j}$ the weight $2^{-j/4}$ for $j\ge J$. Assign the remaining weight to the middle interval. Define
\begin{equation*}
D_s=\sum_i |W_i|^2/(n p_i).
\end{equation*}

Cauchy--Schwarz gives the lower bound. Write $\beta_i^2=\int_{I_i}h_t^2dt/t$. Then $|W_i|/\sqrt n\le\beta_i\sqrt{S_i}$, and on the tails $\beta_i\lesssim2^{-j/2}$. The tails thus contribute $O(2^{-3J/4}) S_v$ to $D_s$. The middle weight tends to one, and the difference between the middle vector and the full vector divided by $\sqrt n$ is at most $C2^{-J/2}\sqrt{S_v}$. Taking $J$ large proves the upper bound.

Gaussian integration by parts gives
\begin{equation*}
|D W_i P|\le\int_{I_i\cap[s,\infty)}
       k\left[(\mathbb E|v_t|^2)^{1/2}+a\sqrt\theta\right]dt/t .
\end{equation*}

The matrix entries here are coefficients of the linear Gaussian modes, so the Frobenius norm incurs no dimension factor. On the middle interval the right side is $O_J(\sqrt{S_i}+\sqrt\theta)$, and on the tails the implicit constant is absolute. Differentiate $D_s$ term by term and sum $\beta_i/p_i$ over the tails to obtain \eqref{e60}. For fixed $s$ there are only finitely many lower intervals. Boundedness of $m_t$ and differentiation of the heat convolution give smooth convergence on the upper tail.
\end{proof}

\begin{lemma}[Rescaling]\label{lem:rescale}
Put $D=D_s$,
\begin{equation*}
\varrho =(1+D/n)^{-1/2},\qquad \Lambda_D =\varrho ^{-1}-1,\qquad \widetilde Z=Q^\top F_s+W .
\end{equation*}

If $|F_s|\le n+\epsilon$ and $\epsilon\ge0$, then $|\varrho \widetilde Z|\le n+\epsilon$. We have
\begin{equation}\label{e61}
\begin{aligned}
 \varrho S_v-2n(1-\varrho )
   &=\varrho (S_v-D+n \Lambda_D ^2)\ge \varrho (R_v+n \Lambda_D ^2-\zeta S_v),\\
 2|P\nabla \varrho |\,|\widetilde Z|&\le(1+\epsilon/n)\varrho ^2|P\nabla D| .
 \end{aligned}
\end{equation}

Given another smooth field $Y$ of length at most $n+\epsilon$, we can also take
\begin{equation*}
\mathcal F=q \varrho \widetilde Z+(1-q)Y,\qquad q=q_0(D/n),
\end{equation*}
where $q_0$ is smooth and nonincreasing, equal to one on $[0,1/4]$ and to $1/4$ on $[1/2,\infty)$. Then $|\mathcal F|\le n+\epsilon$ and
\begin{equation}\label{e62}
\begin{gathered}
 q(1-\varrho )\le\min(1/4,\varrho S_v/n),\\
 (1-q)n+n(1-\varrho )^2\lesssim \varrho n \Lambda_D ^2,\qquad
 |P\nabla q|\,|\varrho \widetilde Z-Y|\lesssim(1+\epsilon/n)\varrho ^2|P\nabla D| .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{e61} substitute $D=n(2\Lambda_D+\Lambda_D^2)$ and differentiate $\varrho$. For \eqref{e62} we first bound the loss in length.
Indeed, \eqref{e60} and $|W|^2/n\le S_v$ give $D\le(1+\zeta)S_v\le2S_v$, hence $1-\varrho =\varrho \Lambda_D \le \varrho D/(2n)\le \varrho S_v/n$. For $D/n\le1/2$ we have $1-\varrho \le1/4$ and for $D/n\ge1/2$ we have $q=1/4$. The other estimates follow from the positive lower bound on $\varrho $ in the transition region and on $\Lambda_D $ wherever $1-q$ is nonzero.
\end{proof}

\section{Absorbing the tilt error}

We return to the sequence in \eqref{e48}. We first dispose of the case in which the tangent projection is constant almost everywhere.

Choose $Q$ with $Q^\top Q=P_0$. If $U=0$, summing \eqref{e9} over the coordinates of $N_0 X$ shows that the position distribution is supported on a single affine plane. Here $N_0=I-P_0$. Hence $S_v=W_s=0$, and Lemma~\ref{lem:lower}, specifically \eqref{e55} with $\theta=0$, gives $2\Psi_s\ge b S_h$ for an absolute constant $b>0$. Take $\mathcal F=Q^\top F_s$, of length at most $n+o(1)$ on the support of the force measure. Here the comparison with $A_\mu$ follows directly from the backward equation. Put $I=[2n,4n]$, $d\pi=4n\,dt/t^2$ and project $F_s$ onto the radius-$n$ ball to obtain $\bar F$. Since $\theta=0$ almost surely, $QN=0$. The mean bound preceding \eqref{e57} and Gaussian Poincar\'e give
\[
 \int_I \mathbb E|T_t(Y_t)-\bar F-\sqrt t QG|^2\,d\pi/t
 \lesssim S_h+o(1).
\]
Indeed the centered part is bounded after division by $t$ by $\mathbb E|J_t-Q|^2$, and the projection changes the mean by $o(1)$. Write $p_t=\mathbb E w_t$ and $r_t=\sqrt t\,\mathbb E g_t(\bar F+\sqrt t QG)$. By \eqref{e50}, $Qp_t=\sqrt t\,\mathbb E[g_t(T_t)-\mathcal D T_t]$. The $1/t$ Lipschitz bound for $g_t$ and the drift square in $S_h$ therefore give $\int_I|Qp_t-r_t|^2d\pi\lesssim S_h+o(1)$. Since $N_0p_t=0$ and $\mathcal{Q}_t(Q^\top r_t)=Q^\top \bar F$, the Lipschitz estimate in \eqref{e10} and Jensen's inequality yield
$\mu|\mathcal F-A_\mu|^2/n\lesssim\mu S_h+o(1)$. By $V_s\ge\log V_B$ and \eqref{e14},
\begin{equation*}
J_c\ge H/2+M_f+cnE+b\mu S_h/2
       -C\sqrt{nE(\mu S_h+o(1))}-o(1).
\end{equation*}

Young's inequality bounds the mixed term by
$b\mu S_h/4+(C^2/b)nE+o(1)$ for each fixed immersion and weight. Choose $c\ge2C^2/b$ and let $s\downarrow0$ to obtain $J_c\ge H/2+M_f+cnE/2$. For $U=0$ the resulting lower bound is at least $\min(1/2,c/2)(H+M_f+nE)$. If the sum vanishes, \eqref{e48} requires $J_c<0$, whereas the bound gives $J_c\ge0$. If it is positive, \eqref{e48} fails once $\epsilon_n<\min(1/2,c/2)$. Thus $U>0$ eventually.

For $U>0$ we choose the smoothing errors relative to $U$ before combining the two comparison fields.

Along \eqref{e48} let $P_0=Q^\top Q$ project onto the leading $n$ eigendirections of $\mu P$. Then $N_0=I-P_0,\ N=I-P$ and $\theta=\operatorname{tr}(N_0P)$, so $\mu\theta=U$. Use the fixed reference field \eqref{e53} and put $\gamma=X_\#\mu$. Write
\begin{equation*}
F=F_s,\quad W=W_s,\quad \widetilde Z=Q^\top F+W,\quad
R_v=S_v-|W|^2/n,
\end{equation*}
with $S_h$ and $S_v$ as defined before Lemma~\ref{lem:lower} and Proposition~\ref{prop:planes}, respectively.  Given $\zeta\in(0,1)$, use Lemma~\ref{lem:majorant} to choose $D=D_s$ and put $\varrho =(1+D/n)^{-1/2},\ \Lambda_D =\varrho ^{-1}-1$.  Unmarked implicit constants are absolute.

For each input first choose $0<s<n$ sufficiently small that $s/n\to0$ and
\begin{equation*}
\mu|e_s-e_0|\le U/n,\qquad
 \sup_{\operatorname{supp}\gamma}|F|\le n+\epsilon,\qquad
 0<\epsilon\le U/[n(1+b_\xi)] .
\end{equation*}

We also impose $s<1$. This choice is possible by \eqref{e14} and \eqref{e53}. Next use \eqref{e15} with the same prior and standard deviation $\sqrt s$. Double the field and convolve with a smooth positive mollifier of sufficiently small scale to obtain $Y_*$. On the support, simultaneously for every projection of rank $n$,
\begin{equation*}
|Y_*|\le n,\qquad e_s+P:D Y_*-n\ge-C_1n^{-1/8}.
\end{equation*}

This follows from Stirling's formula and continuity of $e_s$.
Take $q=q_0(D/n)$ from Lemma~\ref{lem:rescale} and set
\begin{equation}\label{e63}
\begin{aligned}\mathcal F&=q\varrho\widetilde Z+(1-q)Y_*,&\qquad \mathcal V&=\mu(\varrho S_v),\\
\mathcal S&=\mu[\varrho(S_h+R_v+n\Lambda_D^2)],& \mathcal A&=\mu|P(\mathcal F-A_\mu)|^2/n.
\end{aligned}
\end{equation}

The field has norm at most $n+\epsilon$ on the support.

\begin{lemma}[Joint divergence estimate]\label{lem:joint}
Fix $c\ge c_0$, $K>0$, and $0<\zeta<1$. Consider a sequence as in \eqref{e48} with $n\to\infty$ and $U>0$, using the choices of $s,\epsilon,Y_*$ in the construction preceding \eqref{e63} and the fields and integrals in \eqref{e63}. Let $b_0$ be the positive constant in Lemma~\ref{lem:lower}. Suppose a nonnegative $\mu$-integrable function $\mathcal B$ satisfies $2\Psi_s\ge S_v+b_0S_h-\mathcal B$ almost everywhere. Then there are absolute constants $b_1>0$ and $C_2<\infty$ such that
\begin{equation}\label{e64}
\begin{aligned}
 J_c\ \ge{}& b_1(H+M_f+\mathcal S)+\tfrac c2 nE\\
       &-C_2\left(\mu\mathcal B+\zeta\mathcal V+
                          \mathcal A/c\right)
           -o_\zeta(1)(\mathcal S+\mathcal V+U).
 \end{aligned}
\end{equation}

Here $o_\zeta(1)$ tends to zero as $n\to\infty$ along the sequence with $c,K,\zeta$ fixed.
\end{lemma}

\begin{proof}
Since the ball potential is at least $\log V_B$, we have $e_s+P:D \widetilde Z-n\ge\Psi_s$. Applying the product rule with $r=q(1-\varrho )$ gives
\begin{equation*}
\begin{aligned}
 e_s+P:D\mathcal F-n
 &\ge \tfrac{q\varrho }2(S_v+b_0 S_h-\mathcal B)-nr+r e_s\\
 &\qquad -(1-q)C_1n^{-1/8}
       -q|P\nabla \varrho |\,|\widetilde Z|-|P\nabla q|\,|\varrho \widetilde Z-Y_*| .
 \end{aligned}
\end{equation*}

By \eqref{e61} the term $q\varrho S_v/2-nr$ in the first line is at least $q\varrho (R_v+n\Lambda_D ^2-\zeta S_v)/2$. By \eqref{e60}--\eqref{e62} the integral of the three losses on the second line is at most
\begin{equation*}
O(n^{-9/8})\,\mathcal S+
 O_\zeta(n^{-1/2})(\mathcal V+U).
\end{equation*}

Replacing $e_s$ by $e_0$ costs only $O(U/n)$. By \eqref{e14} the quantity $J_c$ is bounded below by $\mu(e_0+P:D\mathcal F-n)$ plus
\begin{equation*}
H/2+M_f+cnE+\mu[(\mathcal F-A_\mu)\cdot Z_f]-\epsilon b_\xi .
\end{equation*}

Since $P Z_f=Z_f$, the drift is bounded below by $-cnE/2-2\mathcal A/c$.

Finally $0\le r\le1/4$ and $\mu r\le\mathcal V/n$. In $\mu(r e_0)$ the constant-weight lower bound preceding \eqref{e49} controls the negative part of $n\log R$, and $\log(m_f/f)$ costs at most $M_f/4$. For $f\le e^4$ we have $\log^+ f\le4$. Elsewhere $f\log f\le(4/3)(f\log f-f+1)$, so $\mu(r\log f)\le4\mathcal V/n+H/3$. Now $q\ge1/4$ gives \eqref{e64}.
\end{proof}

\begin{lemma}[Tangential comparison]\label{lem:tangential}
Take the fields of the construction preceding \eqref{e63}, with $0<s<n$, $0<\zeta<1$, and $|F|\le n+\epsilon$ on $\operatorname{supp}\gamma$, where $\gamma=X_\#\mu$. For any rank-$n$ projection $P$ at a point of this support let $\theta=\operatorname{tr}((I-P_0)P)$ and put
\begin{equation*}
D_A=|P(\mathcal F-A_\mu)|^2/n,\qquad
 E_A=|Q^\top F-A_\mu|^2/n .
\end{equation*}

Then, for $\mathcal F$ as in \eqref{e63}, the following bounds hold pointwise with absolute implicit constants.
\begin{equation}\label{e65}
\begin{aligned}
 E_A&\lesssim S_h+\theta+S_v+\epsilon^2/n,\\
 D_A&\lesssim \varrho (S_h+\theta+S_v+n\Lambda_D ^2)+\epsilon^2/n .
 \end{aligned}
\end{equation}

When $|F|\ge n/2$ we also have
\begin{equation}\label{e66}
D_A\lesssim \varrho \big[S_h+n\Lambda_D ^2+\min(\theta^2,\theta)
            +\min(1,\theta) S_v+S_v^2/n\big]+\epsilon^2/n .
\end{equation}
\end{lemma}

\begin{proof}

\emph{Step 1 (The tangential mean at large variance).}
Take $I=[2n,4n]$ and put $\pi(dt)=4n\,dt/t^2$, a probability measure on $I$. We have $p_t=\mathbb E_G w_t$. Write $\bar F$ for the nearest point to $F$ in the closed ball of radius $n$, so that $|F-\bar F|\le\epsilon$, and define
\begin{equation*}
r_t=\sqrt t\,\mathbb E g_t(\bar F+\sqrt t QG)
      =\phi_t(|\bar F|)\bar F/|\bar F| .
\end{equation*}

Set the value at the origin to zero. The backward equation gives $Q p_t=\sqrt t\,\mathbb E[g_t(T_t(Y_t))-\mathcal D T_t(Y_t)]$. We claim that
\begin{equation}\label{e67}
\int_I |Qp_t-r_t|^2d\pi
     \lesssim S_h+\epsilon^2/n+\min(\theta^2,\theta),\qquad
 \int_I|N_0 p_t|^2d\pi\lesssim S_v .
\end{equation}

The second bound follows from $\mathbb E_G PG=0$ and Jensen's inequality. In the first, $A_s$ controls the mean drift because $\alpha QNG$ has mean zero. By the mean estimate preceding \eqref{e57} and the Gaussian Poincar\'e inequality,
\begin{equation*}
\int_I\mathbb E |T_t(Y_t)-\bar F-\sqrt t(Q+d QN)G|^2\,d\pi/t
       \lesssim S_h+\epsilon^2/n .
\end{equation*}

To compare the two means, insert the intermediate point
$Z_t'=\bar F+\sqrt t(Q+dQN)G$. Since $g_t$ is $1/t$-Lipschitz,
\[
 t\big|\mathbb E[g_t(T_t(Y_t))-g_t(Z_t')]\big|^2
 \le t^{-1}\mathbb E|T_t(Y_t)-Z_t'|^2 .
\]
The preceding integral therefore controls this part of the difference. The two centered Gaussians $QG,(Q+dQN)G$ have covariances $I_n$ and $I_n+(2d+d^2)QNQ^\top $. Put $B_0=QNQ^\top$ and $\beta=2d+d^2$. Coupling by the same standard Gaussian in $\mathbb R^n$ gives squared cost
$\|(I_n+\beta B_0)^{1/2}-I_n\|_{\rm F}^2$.
For an eigenvalue $\lambda$ of $B_0$, the corresponding summand is
$\beta^2\lambda^2/(\sqrt{1+\beta\lambda}+1)^2$.
Since $\sum\lambda=\theta$ and $0\le\lambda\le1$, the cost is at most
\begin{equation*}
C_3\operatorname{tr}[(QNQ^\top )^2]\le C_3\min(\theta^2,\theta)
\end{equation*}
because $d$ is bounded on $I$. In the comparison of the means the factor $\sqrt t$ outside $g_t$ and the factor $\sqrt t$ on the noise cancel its Lipschitz constant $1/t$. Integrating over the probability measure $\pi$ proves \eqref{e67}.

\par\smallskip\emph{Step 2 (The inverse map and the tangential component).}

The radial inverse $\mathcal{Q}_t$ of \eqref{e10} is $2\sqrt t$-Lipschitz and satisfies $\mathcal{Q}_t(Q^\top r_t)=Q^\top \bar F$.  Applying \eqref{e67} and Jensen's inequality gives the first bound in \eqref{e65}. When $|F|\ge n/2$ we have $|r_t|\gtrsim\sqrt n$. For any $v\in\operatorname{im}N_0$,
\begin{equation*}
|Q \mathcal{Q}_t(Q^\top r_t+v)-\bar F|\lesssim |v|^2,\qquad
 |N_0 \mathcal{Q}_t(Q^\top r_t+v)|\le2\sqrt t\,|v|.
\end{equation*}

In the first bound the radial argument changes by at most $|v|^2/|r_t|$, the horizontal projection of the unit direction shrinks by at most $|v|^2/|r_t|^2$, and the output radius is at most $n$. In \eqref{e10} first use \eqref{e67} to replace $Q p_t$ by $r_t$, then take $v=N_0 p_t$. For the horizontal change, average before squaring. For the vertical component use $\|P N_0\|_{\rm op}^2\le\min(1,\theta)$. This gives
\begin{equation*}
|P(A_\mu-Q^\top F)|^2/n\lesssim
 S_h+\min(\theta^2,\theta)+S_v^2/n+\min(1,\theta)S_v+\epsilon^2/n .
\end{equation*}

If $\varrho \ge1/2$, replace $Q^\top F$ by $\mathcal F$. The squared tangential contribution of $\varrho W$ is at most $\min(1,\theta) \varrho ^2 S_v$, and \eqref{e62} bounds the remaining rescaling and mixing costs by a constant times $\varrho n\Lambda_D ^2$. If $\varrho <1/2$, both fields have length at most $n+\epsilon$ and $\varrho n \Lambda_D ^2\ge n/2$. This proves \eqref{e66} and the second bound in \eqref{e65}.
\end{proof}

To bound the normal loss from below we need to distinguish varying slopes from arbitrary intercepts. The following estimate uses a single noisy observation and a truncated quadratic loss.

\begin{lemma}[Truncated quadratic loss]\label{lem:slope}
Let $(X,M,b)$ have an arbitrary joint distribution on $\mathbb R^D\times\mathbb R^{d\times D}\times\mathbb R^d$, where $d,D\ge1$. Suppose $|M|\le A$ almost surely in Frobenius norm, $A\ge0$, and the law of $X$ satisfies $\operatorname{Var}(\varphi(X))\le\lambda\mathbb E|\nabla\varphi(X)|^2$ for all smooth bounded $\varphi$ with bounded derivatives, for some $\lambda\ge0$. For an independent standard Gaussian $G$ in $\mathbb R^D$, any $t>0$, and any measurable $r:\mathbb R^D\to\mathbb R^d$, put
\begin{equation*}
e(G)=\frac{r(X+\sqrt t G)-b}{\sqrt t}-M G .
\end{equation*}

Then
\begin{equation}\label{e68}
\mathbb E \min(|e(G)|^2,A^2)
       \ \ge\ \frac1{400}\frac{t}{t+2\lambda}
                  \mathbb E |M-\mathbb E M|^2 .
\end{equation}
\end{lemma}

\begin{proof}
We may assume $A>0$. Let $\psi$ denote nearest-point projection onto the closed ball of radius $4A$. For any $|M|\le A$ and standard Gaussian $\widetilde G$ put
\begin{equation*}
\Phi(M)=\mathbb E[\psi(M\widetilde G)\widetilde G^\top ] .
\end{equation*}

On this matrix ball,
\begin{equation*}
\tfrac58|M-M'|\le |\Phi(M)-\Phi(M')|\le |M-M'| .
\end{equation*}

The upper bound follows from Bessel's inequality and contractivity. For the lower bound write $B=M-M'$ and pair the difference with $B$. Monotonicity of projection makes the inner product nonnegative for each sample. When $|M\widetilde G|,|M'\widetilde G|\le4A$ it equals $|B\widetilde G|^2$. Each exceptional event costs at most
$\mathbb E(|B\widetilde G|^2|M\widetilde G|^2)/(16A^2)\le3|B|^2/16$, with the same estimate for the other term. This proves $1-6/16=5/8$.

To bound the risk from below introduce an independent copy $G'$ of the noise in the integral. Put $\widetilde G=(G-G')/\sqrt2,\ J=(G+G')/\sqrt2$, so that the two Gaussians are independent. Define
\begin{equation*}
D_x=\psi\left(\frac{r(x+\sqrt t G)-r(x+\sqrt t G')}{\sqrt{2t}}\right),
 \qquad S(x)=\mathbb E_{G,G'}[D_x \widetilde G^\top ].
\end{equation*}

The function $S$ is smooth with bounded derivatives. Translating both observations leaves $\widetilde G$ unchanged. Differentiation of the Gaussian kernel gives
\begin{equation*}
D S(x)=\sqrt{2/t}\ \mathbb E_{G,G'}[D_x\otimes \widetilde G\otimes J].
\end{equation*}

Fix $X=x,M,b$. Replacing $D_x$ by $\psi(M\widetilde G)$ in these two expressions gives $\Phi(M)$ and zero, respectively. Together $\widetilde G_i$ and $\widetilde G_iJ_j$ form an orthonormal family. Apply Bessel's inequality to the difference and then use contractivity and the diameter bound to get
\begin{equation*}
\begin{aligned}
 |S(x)-\Phi(M)|^2+\tfrac t2|D S(x)|^2
 &\le \mathbb E_{G,G'}|D_x-\psi(M\widetilde G)|^2\\
 &\le\mathbb E_{G,G'}\min\big\{|e(G)|^2+|e(G')|^2,64 A^2\big\}\\
 &\le128\,\mathbb E_G\min\{|e(G)|^2,A^2\}.
 \end{aligned}
\end{equation*}

By taking two independent copies, the variance of $\Phi(M)$ is at least $25/64$ times the variance of $M$. After averaging the left side above, the Poincar\'e inequality and completion of the square give a lower bound of $t/(t+2\lambda)$ times the variance of $\Phi(M)$. For $\lambda=0$, $S(X)$ is constant. Since $25/8192>1/400$, this proves \eqref{e68}.
\end{proof}

We first control the normal position and its posterior mean on sets of small measure. These estimates will allow us to apply the truncated loss bound without losing a fixed proportion of the tilt.

Retain the notation of \eqref{e48}, \eqref{e49} and \eqref{e63}. Put $v=N_0(X-\mu X)$. By \eqref{e9} and the hypothesis of \eqref{e2} applied to $|v|$,
\begin{equation*}
\mu |v|^2\le Kn U/2,\qquad
 \operatorname{Ent}_\mu |v|^2\le Kn U .
\end{equation*}

One may first approximate the norm by $\sqrt{|v|^2+\delta^2}$, with squared gradient bounded by $\theta$. For any set $E_n$ of parameter points such that $\mu(E_n)\to0$,
\begin{equation}\label{e69}
\sup_{t>0}\frac1n
   \int_{E_n}\mathbb E_G |N_0(X-m_t(Y_t))|^2d\mu=o_K(U).
\end{equation}

On the whole space in place of $E_n$ the bound is $O(KU)$. Indeed, both the integral of $|v|^2/(n U)$ and its positive logarithmic moment are uniformly bounded, the latter by the entropy estimate and $r\log r\ge-1/e$. Under the joint law, Jensen's inequality for the convex function $r\mapsto r\log^+ r$ gives the same bounds for $|N_0(m_t(Y_t)-\mu X)|^2/(nU)$. Truncate at a fixed large level and estimate the two parts separately to obtain \eqref{e69}.

Write $\mu_E$ for integration over $E=E_n$ without renormalization. By Lemma~\ref{lem:normal} and \eqref{e69},
\begin{equation}\label{e70}
\mathcal V\lesssim\mathcal S+K U,\qquad
 \mu_E(\varrho S_v)\lesssim\mu_E(\varrho R_v)+o_K(U)
       \quad\text{if }\mu(E)\to0 .
\end{equation}

The coefficient of $R_v$ is absolute.

\begin{lemma}[Uniform integrability of the tilt]\label{lem:tilt}
Let $n\to\infty$ along a sequence satisfying \eqref{e48} and \eqref{e49}, with $U=\mu\theta>0$ and $\mathcal S$ as in \eqref{e63}. Fix $c,K>0$ and $\zeta\in(0,1)$ as in the construction preceding \eqref{e63}. Suppose $\mathcal S/U$ stays bounded. For every sequence of measurable sets $E_n\subset\Sigma$ with $\mu(E_n)\to0$, we have
\begin{equation}\label{e71}
\mu_{E_n}\theta=\int_{E_n}\theta\,d\mu=o(U).
\end{equation}
\end{lemma}

\begin{proof}
We argue in two steps. First take $B\ge4$. When $D>B n$ we have $\varrho n \Lambda_D ^2\gtrsim\sqrt B\, n$ and $\theta\le n$, so this part contributes at most $O_K(U/\sqrt B)$. On $D\le B n$ we have $\varrho \ge1/\sqrt{1+B}$. For each fixed $\tau\in(0,1/2)$, eventually $s<\tau n$ along the sequence, so
\begin{equation*}
S_v\ge\tfrac18\log(1/\tau)\,\theta
       -\int_{\tau n}^n\mathbb E |N_0 w_t|^2dt/t .
\end{equation*}

This follows from $k\ge1/2$ and $|a+b|^2\ge |a|^2/2-|b|^2$. On $E$ the integral of the last term is $o_{K,\tau}(U)$ by \eqref{e69} since $t\ge\tau n$. Thus the second part contributes at most
\begin{equation*}
O_K\left(\frac{\sqrt{1+B}}{\log(1/\tau)}\,U\right)+o_{K,\tau}(U).
\end{equation*}

Divide by $U$, take the upper limit along the sequence, then let $\tau\downarrow0$ and finally $B\to\infty$. This proves \eqref{e71}.
\end{proof}

We next apply the slope estimate to the normal projection of the tangent plane, using the interval of variances on which the ball response was inverted.

\begin{lemma}[Lower bound for the rescaled loss]\label{lem:positive}
Let $P_0$ project onto the leading $n$ eigendirections of $\mu P$, let $U=\mu\operatorname{tr}((I-P_0)P)\le1$, and let $\mathcal S$ be defined by \eqref{e63} with $0<s<n$ and $0<\zeta<1$. Suppose the law $X_\#\mu$ satisfies the Euclidean Poincar\'e inequality with constant $Kn/2$ for some $K>0$. Then
\begin{equation}\label{e72}
6\mathcal S\ \ge\ \frac{(1-U)U}{400}
                  \int_{2n}^{4n}\frac{t k^2}{t+Kn}\frac{dt}{t}
 \ \ge\ \frac{2\log2}{10000(2+K)}(1-U)U .
\end{equation}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:slope} with $\lambda=Kn/2$ for each $t\in I=[2n,4n]$, taking
\begin{equation*}
r=N_0m_t,\quad M=k N_0P,\qquad b=N_0 X-t k W/n,\qquad A=\sqrt n .
\end{equation*}

The expression $v_t-h_t W/\sqrt n$ in \eqref{e59} equals $-e(G)$ in \eqref{e68}. On $D\le n$ the integral of the truncated square over $G$ and $dt/t$ is at most $R_v\le\sqrt2 \varrho R_v$. On $D>n$ use only the truncation bound $n\log2\le 6 \varrho n \Lambda_D ^2$. If $\lambda_i$ are the eigenvalues of $\mu P$ in decreasing order, then $\operatorname{Var}(N_0P)=U-\sum_{i>n}\lambda_i^2\ge(1-U)U$. Integration of \eqref{e68} over $I$ gives the first inequality in \eqref{e72}.

For the second, $k\ge1/5$ and $t/(t+Kn)\ge2/(2+K)$ on $I$. Along the sequence \eqref{e48} we have $U\le1$ eventually by \eqref{e49}.
\end{proof}

For the applications below, \eqref{e9} gives the required Poincar\'e bound for $X_\#\mu$ by testing with $\varphi\circ X$ and using $|\nabla_\Sigma(\varphi\circ X)|\le |(\nabla\varphi)\circ X|$.
\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:weighted}]
Fix $c$ above the absolute thresholds in the preceding estimates and $K>0$. We argue along \eqref{e48} with $\zeta,\eta\in(0,1)$ fixed. The implicit constants in the following bounds are absolute apart from the indicated dependencies.

\par\smallskip\emph{Step 1 (Integral estimates from the coarse bound).}

Use \eqref{e55} to choose $\mathcal B=C_4\theta$. Combining \eqref{e65} of Lemma~\ref{lem:tangential} with \eqref{e70} gives
\begin{equation*}
\mathcal A\lesssim \mathcal S+U+\mathcal V+o(U)
                   \lesssim \mathcal S+(1+K)U+o(U).
\end{equation*}

In Lemma~\ref{lem:joint} first choose $c$ large enough to absorb the contribution of $\mathcal S$ from $\mathcal A/c$. Once $\zeta$ is below an absolute constant we can also absorb the contribution of $\mathcal S$ from $\zeta\mathcal V$. By \eqref{e48} we have
$J_c\le\epsilon_n(U+H+M_f+nE)$. Since $o_\zeta(1)\to0$, we obtain
\begin{equation}\label{e73}
H+M_f+nE+\mathcal S+\mathcal V\lesssim(1+K)U .
\end{equation}

The bound on $\mathcal S/U$ allows us to apply Lemma~\ref{lem:tilt}, and $U\to0$ ensures that Lemma~\ref{lem:positive} applies eventually.

We have $\mu(D\ge n)=o(1)$ since $\varrho n \Lambda_D ^2\gtrsim n$ on this set. On the complement $\varrho \ge1/\sqrt2$, so $S_h+S_v+\theta\to0$ in $\mu$-probability. The first inequality in \eqref{e65} and \eqref{e49} now give $|F|/n\to1$ in $\mu$-probability.

\par\smallskip\emph{Step 2 (Absorbing the error at small tilt).}

Fix $\eta\in(0,1)$. For sufficiently large $n$ the hypotheses of \eqref{e56} can fail only on a set of vanishing $\mu$-probability. Apply \eqref{e55} on this set. By \eqref{e71} we can take
\begin{equation*}
\mu\mathcal B\le\eta U+o(U).
\end{equation*}

To estimate $\mathcal A$ let $E_n$ be the set where $|F|<n/2$ or $S_v+\theta>\eta$. Again $\mu(E_n)\to0$. Use the second bound of \eqref{e65} there. The second bound of \eqref{e70} and the estimate \eqref{e71} give, respectively,
\begin{equation*}
\mu_{E_n}(\varrho S_v)\lesssim\mathcal S+o(U),\qquad
 \mu_{E_n}\theta=o(U).
\end{equation*}

On the complement use \eqref{e66}. Thus
\begin{equation*}
\mathcal A\lesssim\mathcal S+\eta(U+\mathcal V)+o(U).
\end{equation*}

Substitute this estimate in \eqref{e64} and use \eqref{e48} and \eqref{e73}. The coefficient of $\mathcal S$ in the estimate for $\mathcal A$ is absolute, so increasing the absolute lower threshold on $c$ absorbs the corresponding term and gives
\begin{equation*}
\mathcal S\ \lesssim\ (1+K)(\zeta+\eta)\,U+o(U).
\end{equation*}

Let $C_*$ be the absolute implicit constant in this last bound. The two absorptions require only an absolute lower bound on $c$ and an absolute upper bound on $\zeta$. For the given $K$, Lemma~\ref{lem:positive} and $U\to0$ give
\[
 \liminf_{n\to\infty}\frac{\mathcal S}{U}
 \ge \delta_K:=\frac{\log 2}{30000(2+K)}>0.
\]
Choose $\zeta$ within the absorption range and $\eta>0$ so small that $C_*(1+K)(\zeta+\eta)<\delta_K/2$. With these choices fixed, division by $U$ and passage to the upper limit give $\limsup \mathcal S/U\le\delta_K/2$, a contradiction.
\end{proof}

\section{Equality and conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
After choosing $c$ fix $K=\max(8c,8192)$. Integrating \eqref{e2} over the decomposition \eqref{e13} gives $n\log R\ge I_\pi/4\ge0$, which proves \eqref{e1}.

Suppose $R=1$. Then $I_\pi=0$, and strict convexity of relative entropy forces $u=1$ for almost every component. Thus the original probability $\rho$ satisfies \eqref{e9}, and \eqref{e2} gives $U=M_f=0$. Vanishing tilt and \eqref{e9} place the entire image in a single affine $n$-plane. In that plane $X$ is a local isometry on the interior, so the second fundamental form vanishes there and, by continuity, on the boundary. Thus $\mathbf H\equiv0$, $L_0=B$, and equality gives $B=n\omega_n^{1/n}V^{1-1/n}$. Since a locally constant function can take distinct values on different components, \eqref{e9} forces the domain to be connected. Finally $M_f=0$ gives multiplicity one almost everywhere.

Identify this plane with $\mathbb R^n$ and write $\Omega=X(\operatorname{int}\Sigma)$. The immersion is a local diffeomorphism in the interior. Two distinct interior preimages would yield an open set covered twice, contradicting multiplicity one almost everywhere. Thus $|\Omega|=V$. By the first variation, the distributional gradient of $\mathbf1_\Omega$ is the negative pushforward of the boundary vector measure, so the perimeter is at most $B$. The Euclidean isoperimetric inequality and its equality case for sets of finite perimeter \cite{Mag} imply that $\Omega$ agrees almost everywhere with a ball and its perimeter equals $B$.

It remains to exclude missing points. Write $B_*$ for the open ball agreeing with $\Omega$ almost everywhere. The first variation gives
\[
 D\mathbf1_{B_*}=D\mathbf1_\Omega=-X_\#(\nu\,d\sigma),
 \qquad |D\mathbf1_{B_*}|\le X_\#d\sigma .
\]
The two positive measures in the inequality have the same total mass $B$, so their difference vanishes.

By support, the entire boundary maps to the sphere. The interior image is open and agrees almost everywhere with the ball, hence lies in the open ball. The compact image contains the closed ball, so every point of the open ball has an interior preimage. In boundary charts extend $X$ smoothly across the boundary. The extension is a local diffeomorphism by the inverse function theorem, and its restriction to the boundary is a local diffeomorphism onto the sphere. Since the interior maps into the open ball, the image of the chart contains a full relative neighborhood in the closed ball. Two preimages of a point on the sphere would give overlapping interior neighborhoods, contradicting interior injectivity. The continuous injection $X$ from a compact manifold into Euclidean space is a homeomorphism onto its image. Since it is also an immersion, it is a smooth embedding. Conversely, on a ball of radius $r$ in an affine $n$-plane we have $\mathbf H=0$, $V=\omega_n r^n$ and $B=n\omega_n r^{n-1}$. Substitution in \eqref{e1} gives equality.
\end{proof}

\section*{AI assistance and author responsibility}
OpenAI Codex assisted with developing the mathematical arguments, deriving estimates, and preparing and revising the English manuscript and its \LaTeX{} source. The authors independently verified all mathematical derivations and proofs and take full responsibility for the content of this paper.

\Needspace{23\baselineskip}

\end{document}